\documentclass[12pt]{amsart}

\usepackage[margin=1in]{geometry}
\usepackage{amssymb}                    
\usepackage{array,booktabs}            
\usepackage{tikz-cd}                    
\usepackage{xurl}                       
\usepackage[colorlinks=true,linkcolor=purple,citecolor=teal,urlcolor=magenta]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem*{maintheorem}{Main Theorem}

\newcommand{\C}{\mathbb{C}}
\newcommand{\Bc}{\mathcal B}
\newcommand{\Ec}{\mathcal E}
\newcommand{\Zc}{\mathcal Z}
\newcommand{\Sc}{\mathcal S}
\newcommand{\Uc}{\mathcal U}
\newcommand{\Hil}{\mathcal H}
\newcommand{\Kc}{\mathcal K}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\ball}[1]{\left(#1 \right)_1}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\ran}{\operatorname{ran}}
\newcommand{\Span}{\operatorname{span}}
\newcommand{\eps}{\varepsilon}
\newcommand{\Ntil}{\widetilde{N}}
\renewcommand{\Re}{\operatorname{Re}}
\numberwithin{equation}{section}
\title[From cyclic nilpotents to a transitive operator]{From cyclic nilpotents to a transitive operator on Hilbert space}

\author{Soumyashant Nayak}
\address{Statistics and Mathematics Unit, Indian Statistical Institute, 8th Mile, Mysore Road, RVCE Post, Bengaluru, Karnataka 560059, India}
\email{soumyashant@isibang.ac.in}


\begin{document}

\begin{abstract}
We give a self-contained account of a recent construction, due to an internal Claude research model at Anthropic, of a bounded linear operator $T$ on a separable infinite-dimensional complex Hilbert space $\mathcal H$ with no non-trivial closed invariant subspace. This answers the invariant subspace problem on Hilbert space in the negative. The operator $T$ is built from cyclic nilpotent operators $T_n$ on finite-dimensional Hilbert spaces $\mathcal K_n$ forming an inductive system. At each stage, a sufficiently large integer $D_n$ is chosen and
\[
\mathcal K_n=\mathcal K_{n-1}\otimes\mathbb C^{D_n},
\]
so that $\mathcal K_n$ is the direct sum of $D_n$ copies of $\mathcal K_{n-1}$, with a specified isometric embedding of $\mathcal K_{n-1}$ into $\mathcal K_n$. The Hilbert space $\mathcal H$ is the Hilbert-space inductive limit of this system. Each $T_n$ is a small perturbation of the ampliation $T_{n-1}\otimes I_{D_n}$. The canonical extensions of the $T_n$ to $\mathcal H$ converge in norm to $T$.

For a polynomial $q$, we say that $q(T)$ separates a pair of non-zero vectors $x,y$ if $\langle q(T)x,y\rangle\ne0$. An operator has no non-trivial closed invariant subspace precisely when every pair of non-zero vectors is separated by some polynomial in the operator. At each finite stage, the construction makes this separation quantitative. For vectors $v,w$ each lying sufficiently close to the unit sphere of the embedded copy $\mathcal K_{n-1}\hookrightarrow\mathcal K_n$, there is a contraction $A\in T_n^2\mathbb C[T_n]$ such that $|\langle Av,w\rangle|$ is bounded below by a positive constant independent of the pair. The inductive step shows that, given contractions $A_-,A_+\in T_{n-1}^2\mathbb C[T_{n-1}]$, one can find a contraction $G\in T_n^2\mathbb C[T_n]$ which is close, in operator norm, to the block operator acting as $A_-$ on the first boundary copy of $\mathcal K_{n-1}$, as $A_+$ on the last boundary copy, and as zero on all the interior copies. Iterating this two-boundary interpolation carries the stage-$n$ separation estimate for pairs of vectors to every later stage. The approximation errors can reduce these lower bounds, but the total reduction is bounded by the sum of the operator-norm errors. The compatibility bounds are chosen sufficiently small that, if $A\in T_n^2\mathbb C[T_n]$ is a contraction and $q_A$ is its unique representing polynomial, then $q_A(T)$ is close to the canonical extension of $A$ to $\mathcal H$. Thus the finite-stage separation estimates for pairs of vectors pass to the limit. With one additional restriction on the compatibility bounds, the same construction gives a quasinilpotent operator $T$.
\end{abstract}

\maketitle

\tableofcontents

\section{Introduction}\label{sec:intro}

Let $\Hil$ be a separable infinite-dimensional complex Hilbert space, and let $\Bc(\Hil)$ denote the algebra of bounded operators on $\Hil$. The invariant subspace problem asks whether every $T\in\Bc(\Hil)$ has a closed invariant subspace other than $\{0\}$ and $\Hil$. An operator with no such subspace is called \emph{transitive}. Transitive operators on Banach spaces were constructed by Enflo \cite{En} and Read \cite{Re1,Re2}, and Read later showed that such an operator on a Banach space can be quasinilpotent \cite{Re3}. On Hilbert space, large classes of operators are known to have invariant subspaces. These include compact operators \cite{AS}, operators commuting with a non-zero compact operator \cite{Lo}, and subnormal operators \cite{Br}. We refer to \cite{RR,CP} for the classical theory.

Two preprints from 2023, by Enflo \cite{Enflo23} and Neville \cite{Neville23}, claim positive solutions of the Hilbert-space problem. The theorem proved below is incompatible with those claims, but we will not discuss their arguments here. In 2026, the AI-generated manuscript \cite{OpenAI26} gave a negative answer to the related hyperinvariant subspace problem by constructing a non-zero quasinilpotent operator with transitive commutant. In December 2026, an internal Claude research model at Anthropic constructed a transitive operator on $\ell^2$ in \cite{Claude26}. The result is accompanied by a formalization in Lean~4 \cite{ClaudeLean,Lean4} using Mathlib \cite{Mathlib}.

We give a self-contained account of the construction in \cite{Claude26} and its proof. The argument naturally separates into two parts. At each finite stage, the flag of invariant subspaces of a cyclic nilpotent gives a positive lower bound, uniform over the relevant pairs $v,w$, for $\abs{\ip{q(T_n)v}{w}}$, where the polynomial $q$ may depend on the pair. An abstract propagation argument then carries these bounds through the successive approximations of $T_{n+1}$ by an ampliation of $T_n$ and into the norm limit. We also observe that the operators may be chosen so that the limiting operator is quasinilpotent (Corollary~\ref{cor:qn}). This refinement is not stated in \cite{Claude26} and is also obtained by Badea \cite{Badea26}, who has given a detailed exposition of the same construction. Keeping these two parts separate makes clear where the finite-dimensional construction ends and the propagation argument begins.

\begin{maintheorem}[see Theorem~\ref{thm:transitive} and Corollary~\ref{cor:qn}]
There is a quasinilpotent operator $T\in\Bc(\Hil)$ whose only closed invariant subspaces are $\{0\}$ and $\Hil$. In particular, the invariant subspace problem on Hilbert space has a negative answer.
\end{maintheorem}

The construction in \cite{Claude26} is stated on $\ell^2$, whereas the operator constructed below acts on an inductive limit of finite-dimensional Hilbert spaces (\S~\ref{subsec:limit}). Since any two separable infinite-dimensional complex Hilbert spaces are unitarily equivalent, and unitary equivalence preserves transitivity and quasinilpotence, the Main Theorem holds on every such space.

The commutant of a transitive operator $T$ has no non-trivial common invariant subspace because $T$ belongs to its own commutant. Indeed, every subspace invariant under the commutant is invariant under $T$. Thus the Main Theorem also yields a non-zero quasinilpotent operator with transitive commutant, as in \cite{OpenAI26}.

\subsection*{Outline of the proof}

We say that an operator $X$ \emph{separates} a pair of vectors $(\xi,\zeta)$ if $\ip{X\xi}{\zeta}\ne0$. An operator $T$ is transitive if and only if every pair of non-zero vectors is separated by a polynomial in $T$. Equivalently, for all non-zero $\xi,\zeta$ there is a polynomial $q$ such that
\[
    \ip{q(T)\xi}{\zeta}\ne0.
\]
The proof uses a quantitative finite-dimensional form of this observation. Let $\Kc$ be finite-dimensional, let $Q\subseteq\Kc\times\Kc$ be compact, and let $E\subseteq\Bc(\Kc)$ be a linear subspace. Since $\Bc(\Kc)$ is finite-dimensional, the unit ball of $E$ is compact in the operator norm. Hence, if every $(v,w)\in Q$ is separated by some operator in $E$, there is a number $\mu>0$ such that, for every $(v,w)\in Q$, some $A\in E$ with $\norm A\le1$ satisfies
\[
    \abs{\ip{Av}{w}}\ge\mu
\]
(Lemma~\ref{lem:compact}). We call such a number $\mu$ a \emph{separation margin}. The successive perturbations $T_n-T_{n-1}\otimes I_{D_n}$ and the errors incurred in approximating prescribed boundary block operators by contractions at the next stage will be chosen small compared with the separation margins already obtained.

We construct a sequence of cyclic nilpotent operators
\[
    T_n\in\Bc(\Kc_n),\qquad
    \Kc_n=\Kc_{n-1}\otimes\C^{D_n},
\]
acting on finite-dimensional spaces. At each stage, a sufficiently large integer $D_n$ is chosen, and $T_n$ is close to the ampliation $T_{n-1}\otimes I_{D_n}$. We regard $\Kc_{n-1}$ as a subspace of $\Kc_n$ via the isometric embedding
\[
    \iota_n(a)=\tfrac1{\sqrt2}(a,0,\ldots,0,a).
\]
Thus $\iota_n(a)$ has first and last components $a/\sqrt2$ and all interior components equal to zero. We refer to the first and last copies of $\Kc_{n-1}$ as the \emph{boundary copies}. The ampliation $T_{n-1}\otimes I_{D_n}$ acts in the same way on every copy of $\Kc_{n-1}$. We perturb it to obtain $T_n$ so that this symmetry is broken. Polynomials in $T_n$ need no longer act identically on the two boundary copies, and suitable polynomials can be chosen to act differently on them.

At stage $n$, we work with the contractions in
\[
    \Ec(T_n)=T_n^2\,\C[T_n].
\]
Writing $S_{\mathcal L}$ for the unit sphere of a Hilbert space $\mathcal L$, the isometric embedding $\iota_n$ induces
\[
    S_{\Kc_{n-1}}\times S_{\Kc_{n-1}}
    \hookrightarrow S_{\Kc_n}\times S_{\Kc_n}.
\]
The finite-dimensional construction in \S~\ref{sec:inductive-extension} has two features. First, every pair in a fixed neighborhood in $\Kc_n\times\Kc_n$ of this embedded product of unit spheres is separated with a uniform positive margin. Second, given contractions $A_-,A_+\in\Ec(T_{n-1})$, the block operator which acts as $A_-$ on one boundary copy, as $A_+$ on the other, and as zero on the interior copies can be approximated in operator norm by a contraction in $\Ec(T_n)$. We refer to this mechanism as \emph{simultaneous boundary interpolation}. The boundary-marker operator at stage $n$ is itself a polynomial in $T_n$ and is chosen close to the operator which acts as $-T_{n-1}$ on the first boundary copy, as $T_{n-1}$ on the last boundary copy, and as $0$ on the interior copies. This asymmetry allows suitable polynomials in $T_n$ to act differently on the two boundary copies and hence to approximate two separately prescribed boundary actions.

Section~\ref{sec:propagation} shows how this approximation allows separation estimates obtained at one stage to survive at all later stages. A vector in $\Kc_m$ has two boundary components, and reading these off gives two retractions $V_m^\pm$ from $\Kc_m$ onto $\Kc_{m-1}$. By applying them repeatedly, a vector in $\Kc_M$, with $M\ge n$, gives rise to $2^{M-n}$ descendants in $\Kc_n$. Each $V_m^\pm$ has norm $\sqrt2$, but the average of $\norm{V_m^-u}^2$ and $\norm{V_m^+u}^2$ never exceeds $\norm u^2$. Consequently, if a pair in $\Kc_M$ lies close to a fixed pair of unit vectors in $\Kc_{n-1}$, then so do most of its descendant pairs in $\Kc_n$. For each such descendant pair, we choose a separator $A\in\Ec(T_n)$ so that the real part of the resulting inner product has a uniform positive lower bound. The corresponding boundary block operators are then approximated successively by contractions in $\Ec(T_{n+1}),\ldots,\Ec(T_M)$. As these block operators are replaced by nearby contractions, this lower bound can decrease by at most the sum of the approximation errors.

Finally, in \S~\ref{sec:iteration}, we choose at each stage a compatibility bound $\tau_{n+1}>0$, and then construct $T_{n+1}$ so that
\[
    \norm{T_{n+1}-T_n\otimes I_{D_{n+1}}}\le\tau_{n+1}.
\]
The bounds are chosen to be summable and sufficiently small relative to the separation margins and the constants controlling the polynomial perturbation estimates already obtained. The canonical extensions of the $T_n$ to the inductive-limit Hilbert space $\Hil=\overline{\bigcup_n\Kc_n}$ then converge in norm to an operator $T$. Although these extensions are nilpotent, they are not compact (see Remark~\ref{rem:noncompact}). If $A\in\ball{\Ec(T_n)}$ and $q_A$ is its unique representing polynomial, then $q_A(T)$ is close to the canonical extension of $A$ to $\Hil$. Hence the finite-stage separation estimates for pairs of vectors pass to the limit, and we conclude that $T$ is transitive (Theorem~\ref{thm:transitive}). Moreover, in Corollary~\ref{cor:qn}, we show that an additional restriction on the compatibility bounds makes the limit quasinilpotent.

\section{Preliminaries: separation, polynomials, and cyclic nilpotents}\label{sec:tools}

We begin with the elementary facts used later. Most of the discussion is finite-dimensional; the characterization of transitivity and the polynomial perturbation estimates are stated on arbitrary Hilbert spaces.

Throughout this article, $\Hil$ denotes a separable infinite-dimensional complex Hilbert space, and $\Kc$ a finite-dimensional complex Hilbert space. Inner products are linear in the first variable. For a subspace $E$ of $\Bc(\Kc)$, we write $\ball E:=\{A\in E:\norm{A}\le1\}$. The elements of $\ball{\Bc(\Kc)}$ are the \emph{contractions}.

We write $\mathbb N:=\{1,2,\ldots\}$ and $[r]_+:=\max\{r,0\}$. Empty sums are $0$, empty products are $1$, and the span of the empty set is $\{0\}$.

\subsection{Separation and compactness}\label{subsec:separation}

\begin{proposition}\label{prop:transitivity}
For $T\in\Bc(\Hil)$, the following are equivalent:
\begin{enumerate}
    \item[\textup{(i)}] $T$ is transitive.
    \item[\textup{(ii)}] for every non-zero $\xi\in\Hil$, the subspace $\C[T]\xi$ is dense in $\Hil$.
    \item[\textup{(iii)}] for all non-zero $\xi,\zeta\in\Hil$, there is a polynomial $q$ with $\ip{q(T)\xi}{\zeta}\ne0$.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) $\Leftrightarrow$ (ii). If $L\ne\Hil$ is a closed invariant subspace of $T$ containing a non-zero vector $\xi$, then $\C[T]\xi\subseteq L$, so that $\C[T]\xi$ is not dense in $\Hil$. Conversely, for a non-zero vector $\xi$, the closure of $\C[T]\xi$ is a closed invariant subspace of $T$ containing $\xi$.

(ii) $\Leftrightarrow$ (iii). The subspace $\C[T]\xi$ fails to be dense in $\Hil$ if and only if there is a non-zero vector $\zeta$ which is orthogonal to it.
\end{proof}

To measure separation quantitatively, we use the following quantities.

\begin{definition}\label{def:separation}
Let $E$ be a complex linear subspace of $\Bc(\Kc)$, and let $v,w\in\Kc$. An operator $A\in\Bc(\Kc)$ is said to \emph{separate} the pair $(v,w)$ if $\ip{Av}{w}\ne0$, and $E$ is said to separate $(v,w)$ if some operator in $E$ does. The \emph{separation function} of $E$ is defined by
\[
    \rho_E(v,w):=\max_{A\in\ball E}\abs{\ip{Av}{w}} .
\]
Thus $\rho_E(v,w)=0$ if and only if $(v,w)$ is not separated by $E$, that is, if and only if $w\perp Ev$. Such a pair is called a \emph{null pair} for $E$, and we denote the set of null pairs for $E$ by $\Zc(E)$. Given a subset $Q$ of $\Kc\times\Kc$, we say that a number $\mu>0$ is a \emph{separation margin for $E$ on $Q$} if
\[
    \rho_E(v,w)\ge \mu\qquad\text{for every }(v,w)\in Q.
\]
\end{definition}

The maximum in the definition of $\rho_E$ is attained. Indeed, $E$ is finite-dimensional, being a subspace of $\Bc(\Kc)$, so that its unit ball $\ball E$ is compact in the operator norm. Thus $\rho_E(v,w)\ge\mu$ if and only if $\abs{\ip{Av}{w}}\ge\mu$ for some contraction $A\in E$. After multiplying such an $A$ by a unimodular scalar, we may arrange that $\ip{Av}{w}$ is real and non-negative. The function $\rho_E$ is continuous on $\Kc\times\Kc$, since for all $v,w,v',w'\in\Kc$, we have
\[
    \abs{\rho_E(v,w)-\rho_E(v',w')}\le\norm{v-v'}\,\norm{w}+\norm{v'}\,\norm{w-w'} .
\]

The separation margins used later all come from the following consequence of compactness. The constants $\mu_j$ arise from this lemma, and the later perturbation bounds are chosen small relative to them.

\begin{lemma}\label{lem:compact}
Let $E$ be a linear subspace of $\Bc(\Kc)$, and let $Q$ be a nonempty compact subset of $\Kc\times \Kc$. If $Q$ contains no null pair for $E$, then $E$ has a separation margin on $Q$, that is, $\inf_{(v,w)\in Q}\rho_E(v,w)>0$.
\end{lemma}

\begin{proof}
The function $\rho_E$ is continuous, and it does not vanish on $Q$ since $Q\cap\Zc(E)=\varnothing$. As $Q$ is compact, $\rho_E$ attains its infimum over $Q$ at some point of $Q$, and so the infimum is positive.
\end{proof}

We also use the following elementary estimate: a fixed polynomial is Lipschitz on the set of contractions.

\begin{lemma}\label{lem:perturbation}
Let $p(z)=\sum_{k=0}^r a_kz^k$ be a polynomial, and let $X,X'$ be contractions on a Hilbert space. Then we have
\[
    \norm{p(X)}\le\sum_{k=0}^r\abs{a_k},\qquad
    \norm{p(X)-p(X')}\le\Bigl(\sum_{k=0}^r k\,\abs{a_k}\Bigr)\norm{X-X'} .
\]
\end{lemma}

\begin{proof}
Since $\norm{X^k}\le1$ for every $k\ge0$, the first inequality is immediate. The second one follows from the identity
\[
    X^k-(X')^k=\sum_{i=0}^{k-1}X^i(X-X')(X')^{k-1-i},
\]
whose $k$ summands each have norm at most $\norm{X-X'}$.
\end{proof}

\subsection{Invariant subspaces of cyclic nilpotents}\label{subsec:cyclic}

All the finite-dimensional operators in our construction are cyclic nilpotents. The invariant subspaces of a cyclic nilpotent form a single flag (Proposition~\ref{prop:cyclic-flag}), and this makes it possible to describe explicitly the pairs of vectors which are not separated by the polynomial spaces used later (Corollary~\ref{cor:null-pairs}).

\begin{definition}\label{def:cyclic}
A nilpotent operator $N$ on a $d$-dimensional Hilbert space $\Kc$ is said to be \emph{cyclic} if there is a vector $e\in \Kc$ such that $e,Ne,\ldots,N^{d-1}e$ is a basis of $\Kc$. Such a vector $e$ is called a \emph{cyclic vector} for $N$.
\end{definition}

Equivalently, $N$ is similar to a single $d\times d$ nilpotent Jordan block. Since the later estimates depend on the norms of the operators involved, we work with $N$ itself and do not replace it by its Jordan form.

\begin{definition}
\label{def:flag}
Let $N$ be a cyclic nilpotent operator on the $d$-dimensional space $\Kc$. We define
\[
    F_k(N):=\ker N^k\quad(0 \le k\le d),\qquad F_k(N):=\{0\}\quad(k<0).
\]
The \emph{height} of a vector $v\in \Kc$ relative to $N$ is defined as
\[
    h_N(v):=\min\{k\ge0:v\in F_k(N)\}.
\]
In particular, $h_N(0)=0$.
\end{definition}

For $0\le k\le d$, we have $F_k(N)=\ran N^{d-k}$, since $\ran N^{d-k}\subseteq\ker N^k$ and both spaces have dimension $k$.

\begin{example}\label{ex:four-dimensional-flag}
Let $R_4:\C^4\to\C^4$ be the nilpotent forward shift given by
\[
    R_4e_1=e_2,\qquad R_4e_2=e_3,\qquad R_4e_3=e_4,\qquad R_4e_4=0.
\]
Then the invariant subspaces of $R_4$ are
\[
0\subset \Span\{e_4\}\subset \Span\{e_3,e_4\}
\subset \Span\{e_2,e_3,e_4\}\subset\C^4.
\]
If $v\in F_k(R_4)\setminus F_{k-1}(R_4)$, then $\C[R_4]v=F_k(R_4)$. Thus the level of $v$ in the flag determines its cyclic subspace. Proposition~\ref{prop:cyclic-flag} shows that the same holds for every cyclic nilpotent.
\end{example}

In the next proposition, we recall the standard fact that the invariant subspaces of a cyclic nilpotent operator are totally ordered by inclusion (see \cite{RR}). In other words, cyclic nilpotent operators are \emph{unicellular}.

\begin{proposition}\label{prop:cyclic-flag}
Let $N$ be a cyclic nilpotent operator on the $d$-dimensional space $\Kc$. Then for every $v\in \Kc$,
\[
    \C[N]v=F_{h_N(v)}(N).
\]
Consequently, the invariant subspaces of $N$ are exactly the members of the flag
\[
F_0(N) \subset F_1(N) \subset \cdots \subset F_d(N).
\]
\end{proposition}

\begin{proof}
If $v=0$, there is nothing to prove. Otherwise, let $k=h_N(v)\ge1$ and let $e$ be a cyclic vector. Since $v\in\ran N^{d-k}$, we may write $v=N^{d-k}p(N)e$ for some polynomial $p$. The condition $v\notin\ran N^{d-k+1}$ tells us that $p(0)\ne0$, so that $p(N)$ is invertible with inverse in $\C[N]$. It follows that
\[
    \C[N]v=\C[N]N^{d-k}e=\ran N^{d-k}=F_k(N).
\]
If $L$ is $N$-invariant, then $L$ is the sum of the cyclic subspaces $\C[N]v$ with $v\in L$. These cyclic subspaces are nested. Since $L$ is finite-dimensional, one of them has maximal dimension and must equal $L$. Hence $L$ is a member of the flag.
\end{proof}

\begin{corollary}\label{cor:null-pairs}
Let $N$ be a cyclic nilpotent operator on the $d$-dimensional Hilbert space $\Kc$, let $F_k(N)$ and $h_N$ be as in Definition~\ref{def:flag}, and let $r$ be a non-negative integer. Then, for every $v\in \Kc$,
\[
    N^r\C[N]v=F_{h_N(v)-r}(N).
\]
In particular, a pair $(v,w)$ is not separated by $N^r\C[N]$ if and only if $w\perp F_{h_N(v)-r}(N)$, and the set of null pairs of $N^r\C[N]$ is given by
\[
    \Zc\bigl(N^r\C[N]\bigr)
      =\bigcup_{k=0}^d F_k(N)\times F_{k-r}(N)^\perp.
\]
\end{corollary}

\begin{proof}
From Proposition~\ref{prop:cyclic-flag}, if $h_N(v)=k$, we have
\[
    N^r\C[N]v=N^rF_k(N)=\ran N^{d-k+r}=F_{k-r}(N).
\]
The null-pair criterion follows immediately. If $v\in F_k(N)$ and $w\perp F_{k-r}(N)$, then $h_N(v)\le k$ and therefore $F_{h_N(v)-r}(N)\subseteq F_{k-r}(N)$, so that $(v,w)$ is a null pair. Conversely, every null pair $(v,w)$ lies in the displayed union, as we see by taking $k=h_N(v)$.
\end{proof}

The operators used for separation in the inductive construction are taken from the ideal $N^2\,\C[N]$, and not from all of $\C[N]$. The reason for the factor $N^2$ will appear in \S~\ref{subsec:boundary-approx}. The quadratic interpolation used there distinguishes the two boundary copies while vanishing on the interior copies.

\begin{definition}\label{def:separators}
For a cyclic nilpotent operator $N$ on the $d$-dimensional space $\Kc$, let
\[
    \Ec(N):=N^2\,\C[N]=\Span\{N^k:2\le k\le d-1\}.
\]
Since $e,Ne,\ldots,N^{d-1}e$ are linearly independent for a cyclic vector $e$, the map $p\mapsto p(N)$ is injective on polynomials of degree less than $d$. Hence each $A\in\Ec(N)$ can be written in exactly one way as
\[
    A=N^2p_A(N)=q_A(N),\qquad q_A(z):=z^2p_A(z),
\]
with $p_A\in\Span\{z^k:0\le k\le d-3\}$.
\end{definition}

Later on, when $N$ is replaced by a nearby operator $X$, we compare $A=q_A(N)$ with $q_A(X)$. For this, we need a bound on the representing polynomials which is uniform over the unit ball of $\Ec(N)$.

\begin{lemma}\label{lem:lipschitz}
Let $N$ be a cyclic nilpotent operator. There is a constant $\Lambda\ge1$, depending only on $N$, with the following property: if $A\in\ball{\Ec(N)}$ and $X,X'$ are contractions on a Hilbert space, then
\[
    \norm{p_A(X)}\le\Lambda,\qquad
    \max\bigl\{\norm{p_A(X)-p_A(X')},\,\norm{q_A(X)-q_A(X')}\bigr\}
       \le\Lambda\,\norm{X-X'}.
\]
\end{lemma}

\begin{proof}
The map $A\mapsto p_A$ is linear between finite-dimensional spaces and is therefore bounded. Hence the coefficients of $p_A$ are uniformly bounded for $A\in\ball{\Ec(N)}$. As $q_A(z)=z^2p_A(z)$, the coefficients of $q_A$ are the same coefficients shifted by two degrees. The result now follows from Lemma~\ref{lem:perturbation}, applied to $p_A$ and $q_A$.
\end{proof}

We fix such a constant once and for all, and denote it by $\Lambda(N)$.

\section{The inductive extension step}\label{sec:inductive-extension}

Throughout this section, $N$ denotes a cyclic nilpotent operator on a $d$-dimensional Hilbert space $\Kc$ with cyclic vector $e$ and $\norm N\le\frac34$, and $0<\tau\le\frac14$. We construct a cyclic nilpotent $\Ntil'$ on a finite direct sum of copies of $\Kc$ which is close to the ampliation of $N$. Pairs of vectors near the embedded unit sphere of $\Kc$ are separated with a uniform positive margin by contractions in $\Ec(\Ntil')$. Moreover, if two contractions in $\Ec(N)$ are prescribed, one on each boundary copy, then the block operator having these two boundary actions and acting as $0$ on the interior copies can be approximated by a contraction in $\Ec(\Ntil')$.

For $D\in\mathbb N$, let $f_1,\ldots,f_D$ be the standard basis of $\C^D$. We write
\[
    \Kc^D:=\Kc\otimes\C^D,
\]
and identify its elements with tuples $v=(v_1,\ldots,v_D)$, where $v_j\in\Kc$. For $1\le j\le D$, the $j$th copy of $\Kc$ is $\Kc^{(j)}:=\Kc\otimes f_j$, and $X\otimes I_D$ denotes the ampliation of $X\in\Bc(\Kc)$ to $\Kc^D$.

\begin{definition}\label{def:boundary}
For an integer $D\ge2$, we define
\[
    \Ntil:=N\otimes I_D\in\Bc(\Kc^D),\qquad
    \Delta_D:=\operatorname{diag}(-1,0,\ldots,0,1)\in\Bc(\C^D),
\]
and
\[
    \Sigma_D:=I_{\Kc}\otimes\Delta_D\in\Bc(\Kc^D),
    \qquad
    Z:=\Ntil\Sigma_D=N\otimes\Delta_D.
\]
We refer to $\Kc^{(1)}$ and $\Kc^{(D)}$ as the \emph{boundary copies}, and to the remaining copies as the \emph{interior copies}. Let
\[
    \pi_-,\pi_+:\Kc^D\to\Kc^D
\]
be the orthogonal projections onto $\Kc^{(1)}$ and $\Kc^{(D)}$, respectively. The embedding $\iota:\Kc\to\Kc^D$, the retractions $V^\pm:\Kc^D\to\Kc$, and the map $W:\Kc^D\to\Kc\oplus\Kc$ which records the two boundary components are
\begin{equation}\label{eq:boundary-maps}
    \iota(a):=\tfrac1{\sqrt2}(a,0,\ldots,0,a),\quad
    V^-v:=\sqrt2\,v_1,\quad
    V^+v:=\sqrt2\,v_D,\quad
    Wv:=\tfrac1{\sqrt2}(V^-v,V^+v).
\end{equation}
\end{definition}

The operator $\Sigma_D$ acts by
\[
    \Sigma_D(v_1,\ldots,v_D)=(-v_1,0,\ldots,0,v_D),
\]
so that $Z$ acts as the operator $-N$ on the first boundary copy, as $0$ on every interior copy, and as the operator $N$ on the last boundary copy. The embedding $\iota$ is isometric, and $V^\pm\iota=I_{\Kc}$. Since $Wv=(v_1,v_D)$, it simply records the first and last components of $v$, and is a contraction. Moreover, for $A_\pm\in\Bc(\Kc)$, we have
\begin{equation}\label{eq:compression}
    W^*(A_-\oplus A_+)W
      =A_-\oplus0\oplus\cdots\oplus0\oplus A_+.
\end{equation}
In other words, the operators acting on the two boundary copies may be prescribed separately. The main task is therefore to approximate these boundary block operators by polynomials in $\Ntil'$.

\begin{theorem}[Inductive extension step]\label{thm:inductive-extension}
Let $N$ be a cyclic nilpotent operator on the $d$-dimensional Hilbert space $\Kc$ with $\norm N\le\frac34$. For every $0<\tau\le\frac14$, there are an integer $D\ge2d+1$, a cyclic nilpotent operator $\Ntil'\in\Bc(\Kc^D)$, and a number $\mu>0$ for which the assertions \textup{(i)--(iii)} below hold. Here $\Ntil=N\otimes I_D$, the embedding $\iota$ is as in \eqref{eq:boundary-maps}, $S_{\Kc}$ denotes the unit sphere of $\Kc$, and
\[
    \Uc:=\bigl\{v\in\Kc^D:\operatorname{dist}(v,\iota(S_{\Kc}))\le\tfrac12\bigr\}.
\]
\begin{enumerate}
    \item[\textup{(i)}] \textup{(approximate compatibility)}
    \[
        \norm{\Ntil'-\Ntil}\le\tau,\qquad \norm{\Ntil'}\le1.
    \]
    \item[\textup{(ii)}] \textup{(finite-stage separation of pairs)}
    \[
        \rho_{\Ec(\Ntil')}(v,w)\ge\mu
        \qquad\text{for all }v,w\in\Uc.
    \]
    \item[\textup{(iii)}] \textup{(boundary approximation)} There is a constant $C(N)\ge\Lambda(N)$, depending only on $N$ and not on $\tau$ or $D$, such that for every $A_-,A_+\in\ball{\Ec(N)}$, there is $G\in\ball{\Ec(\Ntil')}$ with
    \[
        \bigl\lVert G-(A_-\oplus0\oplus\cdots\oplus0\oplus A_+)\bigr\rVert
           \le C(N)\,\tau .
    \]
\end{enumerate}
\end{theorem}

\subsection{Construction of the extension}\label{subsec:construction}

The construction has two steps. We first construct a nilpotent operator $Y$, the boundary-marker operator, which commutes with $\Ntil$ and is close to $Z$. We then modify $\Ntil$ so that its $D$ Jordan chains are joined into a single Jordan chain, producing a cyclic nilpotent $\Ntil'$ such that
\[
    (\Ntil')^d=\eps Y
\]
for some $\eps>0$. Thus one application of $Y$ corresponds, up to the factor $\eps$, to $d$ applications of $\Ntil'$. In particular, $Y$ is a polynomial in $\Ntil'$.

The boundary-marker operator $Y$ plays two distinct roles. For finite-stage separation of pairs of vectors, we arrange that the last boundary copy lies in a low level of the invariant-subspace flag $F_k(\Ntil')=\ker(\Ntil')^k$, while a much higher level of the flag is orthogonal to the first boundary copy. Since $Y=\eps^{-1}(\Ntil')^d$, powers of $Y$ give precisely these two flag estimates (see Proposition~\ref{prop:margin}). For the boundary approximation in part \textup{(iii)}, we instead need polynomials in $\Ntil'$ whose actions on the two boundary copies can be prescribed separately while remaining small on the interior copies. Accordingly, $Y$ is chosen close to $Z$, which acts as the operator $-N$ on the first boundary copy, as $0$ on the interior copies, and as the operator $N$ on the last boundary copy (see Proposition~\ref{prop:boundary-approx}).

We begin with the boundary-marker operator. Since $\Ntil'$ is to be nilpotent on a space of dimension $dD$, the identity $(\Ntil')^d=\eps Y$ requires
\[
    Y^D=\eps^{-D}(\Ntil')^{dD}=0.
\]
We look for $Y$ in the form
\[
    Y=N\otimes\Delta_D'+\tau(I_{\Kc}\otimes R_D),
\]
where $R_D:\C^D\to\C^D$ is the forward shift, and $\Delta_D'=\operatorname{diag}(\alpha_1,\ldots,\alpha_D)$ is close to $\Delta_D$. The shift term moves one copy of $\Kc$ to the next and is what is needed for the splicing and for finite-stage separation of pairs of vectors. If this were the only requirement, we could simply take $\Delta_D'=0$, since $Y=\tau(I_{\Kc}\otimes R_D)$ already satisfies $Y^D=0$. The diagonal term is needed for the boundary approximation. The boundary values $\alpha_1=-1$ and $\alpha_D=1$ make $Y$ close to $Z$.

Simply taking all the interior weights to be zero does not work in general. With $\Delta_D'=\Delta_D$, the calculation in the proof of Proposition~\ref{prop:boundary-marker}-(i) gives only
\[
    Y^D=\Ntil^{\,2}Y^{D-2},
\]
which need not vanish. We therefore seek interior weights of modulus at most $\tau$ such that
\[
    \prod_{j=1}^{D}(1-\alpha_j z)\equiv1\pmod{z^d},
    \qquad \alpha_1=-1,\quad \alpha_D=1.
\]
As the proof of Proposition~\ref{prop:boundary-marker} shows, this condition, together with $\Ntil^d=0$, forces $Y^D=0$. Thus the problem reduces to a scalar one: can the factor $1-z^2$ contributed by the two boundary weights be completed by factors $1-\lambda_i z$ with $|\lambda_i|\le\tau$? The next lemma says that it can. The idea is to cancel the coefficients successively; a product over the $m$th roots of unity changes the coefficient of $z^m$ without affecting any coefficient of lower degree.

\begin{lemma}\label{lem:weights}
Let $d\in\mathbb N$ and $\tau>0$. Then there exist an integer $\ell\ge0$ and complex numbers $\lambda_1,\ldots,\lambda_\ell$ with $\abs{\lambda_i}\le\tau$ such that
\[
    (1-z^2)\prod_{i=1}^\ell(1-\lambda_iz)\equiv1\pmod{z^d}.
\]
When $\ell=0$, the product is understood to be $1$.
\end{lemma}

The proof is given in Appendix~\ref{app:weights}.

\begin{definition}\label{def:boundary-marker}
Let $\ell\ge0$ and $\lambda_1,\ldots,\lambda_\ell\in\C$ be as in Lemma~\ref{lem:weights}. We fix an integer
\[
    D\ge\max\{\ell+2,\,2d+1\},
\]
and define
\[
    \alpha_1:=-1,\qquad\alpha_{i+1}:=\lambda_i\ (1\le i\le \ell),\qquad\alpha_i:=0\ (\ell+2\le i<D),\qquad\alpha_D:=1.
\]
Thus the boundary weights are $-1$ and $1$, the interior weights have modulus at most $\tau$, and
\begin{equation}\label{eq:weights}
    \prod_{j=1}^{D}(1-\alpha_jz)\equiv1\pmod{z^d}.
\end{equation}
Let $\Delta_D':=\operatorname{diag}(\alpha_1,\ldots,\alpha_D)$, and let
\[
    R_D:\C^D\longrightarrow\C^D
\]
be the forward shift defined by $R_Df_j=f_{j+1}$ for $1\le j<D$ and $R_Df_D=0$. The \emph{boundary-marker operator} is defined as
\[
    Y:=N\otimes \Delta_D'+\tau\,(I_{\Kc}\otimes R_D)\in\Bc(\Kc^D).
\]
Thus, for $v=(v_1,\ldots,v_D)$,
\[
    (Yv)_1=\alpha_1Nv_1,\qquad
    (Yv)_j=\alpha_jNv_j+\tau v_{j-1}\quad(2\le j\le D).
\]
\end{definition}

For the rest of this section, $D$ and $Y$ are those of Definition~\ref{def:boundary-marker}. In particular $D\ge2d+1$, which is used in the proof of Proposition~\ref{prop:margin}. Let
\[
    \Kc^D_{\ge k}:=\{v=(v_1,\ldots,v_D)\in\Kc^D:v_j=0\text{ for }1\le j<k\}
    \qquad(1\le k\le D+1),
\]
so that $\Kc^D_{\ge1}=\Kc^D$, $\Kc^D_{\ge2}=(\Kc^{(1)})^\perp$ and $\Kc^D_{\ge D+1}=\{0\}$.

\begin{proposition}\label{prop:boundary-marker}
The boundary-marker operator $Y$ of Definition~\ref{def:boundary-marker} commutes with $\Ntil$ and has the following properties:
\begin{enumerate}
    \item[\textup{(i)}] $Y^D=0$, $\norm Y\le1$ and $\norm{Y-Z}\le2\tau$.
    \item[\textup{(ii)}] $\ran Y^d\subseteq(\Kc^{(1)})^\perp$ and $Y^d\Kc^{(D)}=\{0\}$.
    \item[\textup{(iii)}] the vectors
    \[
        x_i^{(j)}:=Y^{j-1}\bigl(N^{i-1}e\otimes f_1\bigr)
        \qquad(1\le i\le d,\ 1\le j\le D)
    \]
    form a basis of $\Kc^D$, and
    \begin{gather*}
        \Ntil x_i^{(j)}=x_{i+1}^{(j)}\ (i<d),\qquad
        \Ntil x_d^{(j)}=0,\\
        Yx_i^{(j)}=x_i^{(j+1)}\ (j<D),\qquad
        Yx_i^{(D)}=0.
    \end{gather*}
\end{enumerate}
\end{proposition}

\begin{proof}[Proof of Proposition~\ref{prop:boundary-marker}]
Both $N\otimes \Delta_D'$ and $I_{\Kc}\otimes R_D$ commute with $\Ntil=N\otimes I_D$, and hence so does $Y$.

(i) For each $1\le k\le D$, the operator $Y-\alpha_k\Ntil=N\otimes(\Delta_D'-\alpha_k I_D)+\tau(I_{\Kc}\otimes R_D)$ maps $\Kc^D_{\ge k}$ into $\Kc^D_{\ge k+1}$. Since these factors commute, applying them in the order $k=1,\ldots,D$, we get
\[
    \prod_{j=1}^{D}(Y-\alpha_j\Ntil)=0.
\]
If we write $\prod_{j=1}^{D}(1-\alpha_jz)=\sum_{k=0}^{D}a_kz^k$, then the left-hand side is equal to $\sum_{k=0}^{D}a_k\Ntil^kY^{D-k}$. Since $\Ntil^d=0$ and the coefficients of degrees $1,\ldots,d-1$ vanish by \eqref{eq:weights}, we conclude that $Y^D=0$. Furthermore, since $\Delta_D'-\Delta_D$ is diagonal with entries of modulus at most $\tau$, and $\norm{\Delta_D'}=1$, we have
\[
    \norm{Y-Z}\le \norm N\,\tau+\tau\le2\tau,
    \qquad \norm Y\le\norm N+\tau\le1.
\]

(ii) Consider the expansion of $Y^d$ as a sum of noncommutative words in $N\otimes\Delta_D'$ and $\tau(I_{\Kc}\otimes R_D)$, that is, products of $d$ factors, each equal to one of these two operators. The word containing no factor $I_{\Kc}\otimes R_D$ is
\[
N^d\otimes(\Delta_D')^d=0,
\]
and every other word contains at least one factor $I_{\Kc}\otimes R_D$. The range of $I_{\Kc}\otimes R_D$ is contained in $\Kc^D_{\ge2}$, and $\Kc^D_{\ge2}$ is invariant under both $N\otimes\Delta_D'$ and $I_{\Kc}\otimes R_D$. Thus
\[
\ran Y^d\subseteq \Kc^D_{\ge2}=(\Kc^{(1)})^\perp.
\] On the other hand, since $R_Df_D=0$ and $\alpha_D=1$, the last boundary copy $\Kc^{(D)}$ is invariant under $Y$, and $Y$ coincides with $\Ntil$ on it. Since $\Ntil^d=0$, it follows that $Y^d\Kc^{(D)}=\{0\}$.

(iii) For $2\le j\le D$, the unique word in $Y^{j-1}$ containing $j-1$ copies of the shift is $\tau^{j-1}(I_{\Kc}\otimes R_D^{j-1})$, and a word with fewer copies of the shift maps $\Kc^{(1)}$ into an earlier copy. Thus for every $w\in\Kc$,
\[
    Y^{j-1}(w\otimes f_1)-\tau^{j-1}w\otimes f_j
      \in \Kc^{(1)}\oplus\cdots\oplus \Kc^{(j-1)}.
\]
For $j=1$, the corresponding assertion is immediate. For fixed $j$, the $\Kc^{(j)}$-component of $x_i^{(j)}$ is $\tau^{j-1}N^{i-1}e$, while all its other components lie in the earlier copies $\Kc^{(1)},\ldots,\Kc^{(j-1)}$. Since $e,Ne,\ldots,N^{d-1}e$ is a basis of $\Kc$, it follows inductively on $j$ that the vectors $x_i^{(j)}$ form a basis of $\Kc^D$. Since $Y$ commutes with $\Ntil$, we have $\Ntil x_i^{(j)}=Y^{j-1}(N^ie\otimes f_1)$, which is equal to $x_{i+1}^{(j)}$ for $i<d$, and to $0$ for $i=d$. Finally, by definition, $Yx_i^{(j)}=x_i^{(j+1)}$ for $j<D$, and from part (i), we have $Yx_i^{(D)}=Y^D(N^{i-1}e\otimes f_1)=0$.
\end{proof}

With respect to the basis
\[
    \{x_i^{(j)}:1\le i\le d,\ 1\le j\le D\}
\]
of $\Kc^D$ from Proposition~\ref{prop:boundary-marker}-(iii), the ampliation $\Ntil=N\otimes I_D$ has $D$ separate Jordan chains,
\[
    x_1^{(j)}\longmapsto x_2^{(j)}\longmapsto\cdots\longmapsto x_d^{(j)}\longmapsto0,
    \qquad 1\le j\le D.
\]
We join these chains by sending the last vector of each chain to $\eps$ times the first vector of the next. The resulting operator $\Ntil'$ therefore has one Jordan chain through all $dD$ basis vectors and is cyclic nilpotent. Since $Y$ moves each $x_i^{(j)}$ to $x_i^{(j+1)}$, $d$ applications of $\Ntil'$ correspond to one application of $Y$, multiplied by $\eps$, giving $(\Ntil')^d=\eps Y$. In the picture below, the solid arrows are the two summands of $\Ntil'=\Ntil+\eps L$ from Proposition~\ref{prop:splicing}, and the dashed arrows show the action of $Y$.
\[
\begin{tikzcd}[column sep=2.4em,row sep=2.4em]
x_1^{(1)} \arrow[r,"\Ntil"] \arrow[d,dashed,"Y"'] & x_2^{(1)} \arrow[r,"\Ntil"] & \cdots \arrow[r,"\Ntil"] & x_d^{(1)} \arrow[dlll,"\eps L" description, near start, start anchor=south west, end anchor=north east]\\
x_1^{(2)} \arrow[r,"\Ntil"] \arrow[d,dashed,"Y"'] & x_2^{(2)} \arrow[r,"\Ntil"] & \cdots \arrow[r,"\Ntil"] & x_d^{(2)} \arrow[dlll,"\eps L" description, near start, start anchor=south west, end anchor=north east]\\
\vdots \arrow[d,dashed,"Y"'] & & & \vdots \arrow[dlll,"\eps L" description, near start, start anchor=south west, end anchor=north east]\\
x_1^{(D)} \arrow[r,"\Ntil"] & x_2^{(D)} \arrow[r,"\Ntil"] & \cdots \arrow[r,"\Ntil"] & x_d^{(D)} \arrow[r] & 0
\end{tikzcd}
\]
The linking operator $L$ supplies the diagonal arrows. No a priori bound on $\norm L$ is needed, since its norm is absorbed into the scalar $\eps$.

\begin{proposition}\label{prop:splicing}
Define the linking operator $L\in\Bc(\Kc^D)$ on the basis of Proposition~\ref{prop:boundary-marker}-(iii) by
\[
    Lx_d^{(j)}:=x_1^{(j+1)}\quad(1\le j<D),\qquad
    Lx_d^{(D)}:=0,\qquad
    Lx_i^{(j)}:=0\quad(i<d),
\]
and set
\[
    \eps:=\frac{\tau}{\max\{1,\norm L\}},\qquad \Ntil':=\Ntil+\eps L .
\]
Then $\Ntil'$ is cyclic nilpotent, $e\otimes f_1$ is a cyclic vector for it, $\norm{\Ntil'-\Ntil}\le\tau$ and $\norm{\Ntil'}\le1$. Moreover,
\[
    (\Ntil')^d=\eps Y ,
\]
so that $Y=\eps^{-1}(\Ntil')^d$ is a polynomial in $\Ntil'$.
\end{proposition}

\begin{proof}
By the choice of $\eps$, we have $\norm{\Ntil'-\Ntil}=\eps\norm L\le\tau$, and hence $\norm{\Ntil'}\le\norm N+\tau\le1$. From Proposition~\ref{prop:boundary-marker}-(iii), we have
\begin{equation}\label{eq:spliced-chain}
    \Ntil'x_i^{(j)}=x_{i+1}^{(j)}\ (i<d),\qquad \Ntil'x_d^{(j)}=\eps\,x_1^{(j+1)}\ (j<D),\qquad \Ntil'x_d^{(D)}=0 .
\end{equation}
We list the basis along the spliced chain, with the appropriate powers of $\eps$. Let
\[
    u_{(j-1)d+i-1}:=\eps^{j-1}\,x_i^{(j)}\qquad(1\le i\le d,\ 1\le j\le D),
\]
and $u_k:=0$ for $k\ge dD$. Then $u_0,\ldots,u_{dD-1}$ is a basis of $\Kc^D$ with $u_0=e\otimes f_1$, and \eqref{eq:spliced-chain} tells us that
\[
    \Ntil'u_k=u_{k+1}\qquad(k\ge0).
\]
Thus $\Ntil'$ is cyclic nilpotent with cyclic vector $e\otimes f_1$, and $(\Ntil')^du_k=u_{k+d}$ for every $k\ge0$. Let $k=(j-1)d+i-1$ with $1\le i\le d$ and $1\le j\le D$. If $j<D$, then we have
\[
    u_{k+d}=\eps^{j}x_i^{(j+1)}=\eps\,Y\bigl(\eps^{j-1}x_i^{(j)}\bigr)=\eps\,Yu_k .
\]
If $j=D$, then $u_{k+d}=0$ and $Yu_k=\eps^{D-1}Yx_i^{(D)}=0$. Thus $(\Ntil')^du_k=\eps\,Yu_k$ for every basis vector $u_k$, and we conclude that $(\Ntil')^d=\eps Y$.
\end{proof}

The possible smallness of $\eps$ causes no difficulty. Any constants depending on $\Ntil'$, in particular the separation margin $\mu$ produced for $\Ntil'$ and the constant $C(\Ntil')$ used at the next stage, are fixed before the next compatibility bound is chosen (see \S~\ref{subsec:scales}).

\subsection{Finite-stage separation of pairs}\label{subsec:local}

\begin{proposition}\label{prop:margin}
Let
\[
    \Uc:=\bigl\{v\in\Kc^D:\operatorname{dist}(v,\iota(S_{\Kc}))\le\tfrac12\bigr\}.
\]
With $\Ntil'$ as in Proposition~\ref{prop:splicing}, the following hold.
\begin{enumerate}
    \item[\textup{(i)}] If $(v,w)$ is a null pair for
    \[
        \Ec(\Ntil')=(\Ntil')^2\C[\Ntil'],
    \]
    then
    \[
        v\perp\Kc^{(1)}
        \qquad\text{or}\qquad
        w\perp\Kc^{(D)}.
    \]

    \item[\textup{(ii)}] There is a number $\mu>0$ such that
    \[
        \rho_{\Ec(\Ntil')}(v,w)\ge\mu
        \qquad\text{for all }v,w\in\Uc.
    \]
\end{enumerate}
\end{proposition}

\begin{proof}
From Proposition~\ref{prop:splicing}, we have $(\Ntil')^{d^2}=\eps^dY^d$, and from Proposition~\ref{prop:boundary-marker}-(ii), it follows that
\[
    \ran(\Ntil')^{d^2}\subseteq(\Kc^{(1)})^\perp,
    \qquad
    \Kc^{(D)}\subseteq\ker(\Ntil')^{d^2}.
\]
Let $F_k:=F_k(\Ntil')=\ker(\Ntil')^k$ denote the flag of invariant subspaces associated with the cyclic nilpotent $\Ntil'$. Since $\Ntil'$ acts on the $dD$-dimensional space $\Kc^D$, we have
\[
    F_{dD-d^2}=\ran(\Ntil')^{d^2},
    \qquad
    F_{d^2}=\ker(\Ntil')^{d^2}.
\]
Thus the last boundary copy lies in a low level of the flag, while a much higher level is orthogonal to the first boundary copy. Indeed, $d^2<dD-d^2$ since $D\ge2d+1$, the last boundary copy is contained in $F_{d^2}$, whereas $F_{dD-d^2}$ is orthogonal to the first boundary copy:
\[
\setlength{\arraycolsep}{2pt}
\begin{array}{ccccccccccccc}
    F_0&\subseteq&\cdots&\subseteq&F_{d^2}&\subseteq&\cdots&\subseteq&F_{dD-d^2}&\subseteq&\cdots&\subseteq&F_{dD}\\
    &&&&\rotatebox[origin=c]{90}{$\subseteq$}&&&&\perp&&&&\\
    &&&&\Kc^{(D)}&&&&\Kc^{(1)}&&&&
\end{array}
\]

Now let $(v,w)$ be a null pair for $\Ec(\Ntil')=(\Ntil')^2\,\C[\Ntil']$, and let $k:=h_{\Ntil'}(v)$. By Corollary~\ref{cor:null-pairs}, $v\in F_k$ and $w\perp F_{k-2}$. If $k\le dD-d^2$, then we have
\[
    v\in F_k\subseteq F_{dD-d^2}\subseteq(\Kc^{(1)})^\perp.
\]
If $k>dD-d^2$, then since $D\ge2d+1$, we have $dD\ge2d^2+1$, and hence
\[
    k-2\ge dD-d^2-1\ge d^2.
\]
Thus $F_{k-2}\supseteq F_{d^2}\supseteq\Kc^{(D)}$, so that $w\perp\Kc^{(D)}$. This proves part \textup{(i)}.

Let $v\in\Uc$. Choose $a\in S_{\Kc}$ with $\norm{v-\iota(a)}\le\frac12$. Since the first and last boundary components of $\iota(a)$ both have norm $1/\sqrt2$, we have
\[
    \norm{v_1},\norm{v_D}\ge\frac1{\sqrt2}-\frac12>0.
\]
Thus $v$ is orthogonal to neither boundary copy. Part \textup{(i)} therefore shows that no pair $v,w\in\Uc$ is a null pair for $\Ec(\Ntil')$. Since $\Uc$ is closed and bounded in the finite-dimensional space $\Kc^D$, it is compact. Lemma~\ref{lem:compact}, applied to the compact set $\Uc\times\Uc$, now gives the uniform positive separation margin in part \textup{(ii)}.
\end{proof}

\subsection{Simultaneous boundary interpolation}\label{subsec:boundary-approx}

Given contractions $A_-,A_+\in\Ec(N)$, we want to approximate, by a polynomial in $\Ntil'$, the operator which acts as $A_-$ and $A_+$ on the two boundary copies and vanishes on the interior copies. This cannot be achieved with polynomials in $\Ntil$, since such polynomials act identically on every copy. Since $\Sigma_D$ acts as $-1$ on the first boundary copy, as $0$ on the interior copies, and as $1$ on the last boundary copy, Lagrange interpolation at the points $-1,0,1$ expresses the boundary projections $\pi_-$ and $\pi_+$ as polynomials in $\Sigma_D$:
\[
    \pi_\pm=g_\pm(\Sigma_D),\qquad g_-(x):=\tfrac12(x^2-x),\qquad g_+(x):=\tfrac12(x^2+x).
\]
The operator $\Sigma_D$ itself is not a polynomial in $\Ntil'$, and we make no attempt to approximate it. Instead, we work with $Z=\Ntil\Sigma_D$, which is approximated by the boundary-marker operator $Y$, a polynomial in $\Ntil'$. Since $\Sigma_D$ commutes with $\Ntil$, multiplying the interpolation formulas by $\Ntil^{\,2}$, we get
\begin{equation}\label{eq:exact-boundary}
    \Ntil^{\,2}\pi_\pm=\tfrac12\bigl(Z^2\pm\Ntil Z\bigr).
\end{equation}
Replacing $(\Ntil,Z)$ by $(\Ntil',Y)$ on the right-hand side, we obtain polynomials in $\Ntil'$ which approximate the operators $\Ntil^{\,2}\pi_\pm$. The factor $\Ntil^{\,2}$ is the reason for using the space $\Ec(N)=N^2\,\C[N]$ (see Remark~\ref{rem:degree-two}).

\begin{proposition}\label{prop:boundary-approx}
Let $C(N):=18\,\Lambda(N)$, which depends only on $N$, and in particular, not on $\tau$ or $D$. Then for every $A_-,A_+\in\ball{\Ec(N)}$, there is $G\in\ball{\Ec(\Ntil')}$ such that
\[
    \bigl\lVert G-(A_-\oplus0\oplus\cdots\oplus0\oplus A_+)\bigr\rVert
       \le C(N)\,\tau .
\]
\end{proposition}

\begin{proof}
Let $\Lambda:=\Lambda(N)$, and write $A_\pm=N^2p_\pm(N)$ with $p_\pm:=p_{A_\pm}$. We define
\[
    H_\pm:=Z^2\pm\Ntil Z,\qquad H_\pm':=Y^2\pm\Ntil'Y .
\]
From \eqref{eq:exact-boundary}, we have
\[
    B:=A_-\oplus0\oplus\cdots\oplus0\oplus A_+
      =\tfrac12\,p_-(\Ntil)H_-+\tfrac12\,p_+(\Ntil)H_+,
\]
and $\norm B\le1$. Since $Y=\eps^{-1}(\Ntil')^d$, both $Y^2$ and $\Ntil'Y$ lie in $(\Ntil')^2\C[\Ntil']$. We define
\[
    G_0:=\tfrac12\,p_-(\Ntil')H_-'+\tfrac12\,p_+(\Ntil')H_+',
\]
so that $G_0\in\Ec(\Ntil')$.

The operators $\Ntil$, $\Ntil'$, $Y$ and $Z$ are contractions, and from Propositions~\ref{prop:boundary-marker} and~\ref{prop:splicing}, we have
\[
    \norm{\Ntil'-\Ntil}\le\tau,\qquad \norm{Y-Z}\le2\tau.
\]
Thus $\norm{H_\pm'}\le2$ and
\[
    \norm{H_\pm'-H_\pm}
      \le\norm{Y^2-Z^2}+\norm{\Ntil'Y-\Ntil Z}
      \le2\norm{Y-Z}+\norm{\Ntil'-\Ntil}+\norm{Y-Z}
      \le7\tau .
\]
From Lemma~\ref{lem:lipschitz}, we have $\norm{p_\pm(\Ntil)}\le\Lambda$ and $\norm{p_\pm(\Ntil')-p_\pm(\Ntil)}\le\Lambda\tau$. For each choice of sign,
\[
    p_\pm(\Ntil')H_\pm'-p_\pm(\Ntil)H_\pm
      =\bigl(p_\pm(\Ntil')-p_\pm(\Ntil)\bigr)H_\pm'
       +p_\pm(\Ntil)\bigl(H_\pm'-H_\pm\bigr),
\]
and hence the difference on the left has norm at most $2\Lambda\tau+7\Lambda\tau=9\Lambda\tau$. It follows that
\[
    \norm{G_0-B}\le9\Lambda\tau .
\]

Finally, let $G:=G_0/\max\{1,\norm{G_0}\}$, so that $G\in\ball{\Ec(\Ntil')}$. Since $\norm B\le1$, we have
\[
    \norm{G-G_0}=[\norm{G_0}-1]_+\le\norm{G_0-B},
\]
and we conclude that
\[
    \norm{G-B}\le18\Lambda\tau=C(N)\,\tau. \qedhere
\]
\end{proof}

For the rest of the article, $C(N)$ denotes this constant, which satisfies $C(N)\ge\Lambda(N)$.

\begin{remark}\label{rem:degree-two}
If we use the larger space $N\,\C[N]$ in place of $\Ec(N)$, then finite-stage separation of pairs still holds as soon as $D\ge2d$. However, the boundary-approximation argument used here fails. Indeed, the degree-one interpolation available from $\Ntil$ and $Z=\Ntil\Sigma_D$ has the form $\Ntil(\kappa I_{\Kc^D}+\lambda\Sigma_D)$, whose values $(\kappa-\lambda,\kappa,\kappa+\lambda)$ on the three regions cannot isolate either of the boundary copies.
\end{remark}

\begin{proof}[Proof of Theorem~\ref{thm:inductive-extension}]
Let $D$ and $Y$ be as in Definition~\ref{def:boundary-marker}, and let $\Ntil'$ be as in Proposition~\ref{prop:splicing}. By that proposition, $\Ntil'$ is cyclic nilpotent and satisfies \textup{(i)}. Assertion \textup{(ii)} follows from Proposition~\ref{prop:margin}. Finally, assertion \textup{(iii)} follows from Proposition~\ref{prop:boundary-approx}, together with \eqref{eq:compression}, with $C(N)=18\,\Lambda(N)$, which does not depend on $\tau$.
\end{proof}

\begin{example}\label{ex:first-stage}
Let $\Kc=\C$ and $N=0$, as at the first stage of the iteration in \S~\ref{subsec:scales}. For any $D\ge3$, the construction yields the boundary-marker operator $Y=\tau R_D$ and the operator $\Ntil'=\tau^2R_D$ on $\C^D$, which is a multiple of the nilpotent shift. In this case, $\Ec(\Ntil')=\Span\{R_D^2,\ldots,R_D^{D-1}\}$, and the single contraction $R_D^{D-1}\in\Ec(\Ntil')$ already separates every pair covered by Theorem~\ref{thm:inductive-extension}-(ii). Since $\ip{R_D^{D-1}v}{w}=v_1\,\overline{w_D}$, every pair $(v,w)$ as in Theorem~\ref{thm:inductive-extension}-(ii) satisfies $\abs{\ip{R_D^{D-1}v}{w}}\ge(1/\sqrt2-\frac12)^2$. The boundary-approximation assertion is vacuous at this stage, because $\Ec(N)=\{0\}$.
\end{example}

\section{Separation estimates at later stages}\label{sec:propagation}

The previous section supplies the finite-dimensional ingredients. Only three of them enter the propagation argument: a finite-stage separation estimate for pairs of vectors, approximation of the corresponding boundary block operators, and the boundary retractions $V_m^\pm$, together with the contractivity of the associated maps $W_m$. Fix integers $1\le n\le M$. In the abstract formulation below, for $m=n,\ldots,M$, the operators allowed at stage $m$ are the contractions in the linear space $E_m\subseteq\Bc(\Kc_m)$. Starting with a pair $(v,w)\in\Kc_M\times\Kc_M$, we apply the boundary retractions successively to obtain branch pairs in the earlier space $\Kc_n$. We separate those branch pairs that remain in the finite-stage separation neighborhood using operators in $\ball{E_n}$, then combine these operators back up the chain, approximating the required boundary block operator at each step. Schematically,
\[
\begin{aligned}
(v,w)\in\Kc_M^2
&\longrightarrow \{\text{branch pairs in }\Kc_n^2\}\\
&\longrightarrow \{\text{contractions in }E_n\}
\longrightarrow \text{one contraction in }E_M.
\end{aligned}
\]
Applying the boundary retractions introduces no approximation. Approximation error enters only when, on passing from stage $m-1$ to stage $m$, the required boundary block operator on $\Kc_m$ is replaced by a nearby contraction in $E_m$.

Let
\[
    \Kc_{n-1}\subseteq \Kc_n\subseteq\cdots\subseteq \Kc_M
\]
be finite-dimensional Hilbert spaces. For each $m\in\{n+1,\ldots,M\}$, let
\[
    V_m^\pm:\Kc_m\to \Kc_{m-1}
\]
be linear retractions, that is, $V_m^\pm a=a$ for every $a\in\Kc_{m-1}$, and assume that the operator
\[
    W_m:\Kc_m\to \Kc_{m-1}\oplus \Kc_{m-1},
    \qquad
    W_mu:=\tfrac1{\sqrt2}(V_m^-u,V_m^+u),
\]
is a contraction. In the cyclic-nilpotent construction of the previous section, $W_m$ simply records the first and last components of a vector in $\Kc_m$; consequently, $W_m^*W_m$ is the orthogonal projection onto the two boundary copies. In the argument below, only the contractivity of $W_m$ is used.

The boundary block map is defined from these retractions. Given $A_-,A_+\in\Bc(\Kc_{m-1})$, put
\[
    \Phi_m(A_-,A_+):=W_m^*(A_-\oplus A_+)W_m.
\]
Then
\begin{equation}\label{eq:lift-dual}
    \ip{\Phi_m(A_-,A_+)v}{w}
      =\tfrac12\ip{A_-V_m^-v}{V_m^-w}
       +\tfrac12\ip{A_+V_m^+v}{V_m^+w}
      \qquad(v,w\in\Kc_m).
\end{equation}
Thus $\ip{\Phi_m(A_-,A_+)v}{w}$ is the average of the two inner products obtained after applying the boundary retractions. Iterating this identity gives the propagation argument. The exact boundary block operator on $\Kc_m$ need not itself lie in $E_m$, so we replace it by a nearby contraction in $E_m$. This replacement is the only source of error in the propagation argument.

By a \emph{branch}, we mean a choice of sign $s_m\in\{-,+\}$ for each stage $m=n+1,\ldots,M$. Let $\Sc_{n,M}:=\{-,+\}^{\{n+1,\ldots,M\}}$ denote the set of branches. For a branch $s$, we define
\[
    V^s:=V_{n+1}^{s_{n+1}}V_{n+2}^{s_{n+2}}\cdots V_M^{s_M}:
    \Kc_M\to\Kc_n,
\]
where the rightmost map acts first. Every $V^s$ restricts to the identity on $\Kc_n$. We collect all the branch retractions into the map $W_{n,M}$,
\begin{equation}\label{eq:iterated-column}
    W_{n,M}:\Kc_M\longrightarrow
       \bigoplus_{s\in\Sc_{n,M}}\Kc_n,
    \qquad
    W_{n,M}u:=2^{-(M-n)/2}\bigl(V^su\bigr)_{s\in\Sc_{n,M}}.
\end{equation}
Separating the choice made at the top stage $M$ from the rest of a branch, that is, writing $s=(s',s_M)$ with $s'\in\Sc_{n,M-1}$, we have $V^s=V^{s'}V_M^{s_M}$, and therefore
\begin{equation}\label{eq:column-factor}
    W_{n,M}
      =\bigl(W_{n,M-1}\oplus W_{n,M-1}\bigr)\,W_M.
\end{equation}
In \eqref{eq:column-factor}, the set $\Sc_{n,M-1}$ and the maps $V^{s'}$ and $W_{n,M-1}$ are defined as above with $M-1$ in place of $M$, and $W_{n,n}:=I_{\Kc_n}$. The factorization \eqref{eq:column-factor} expresses $W_{n,M}$ as a composition of contractions. Hence $W_{n,M}$ is itself a contraction. For a family $(A_s)_{s\in\Sc_{n,M}}$ of operators on $\Kc_n$, a direct computation from \eqref{eq:iterated-column} gives
\begin{equation}\label{eq:block-average}
    W_{n,M}^*
      \left(\bigoplus_{s\in\Sc_{n,M}}A_s\right)
      W_{n,M}
      =2^{-(M-n)}
       \sum_{s\in\Sc_{n,M}}(V^s)^*A_sV^s .
\end{equation}
Thus \eqref{eq:block-average} is simply the iterated form of \eqref{eq:lift-dual}. Since $W_{n,M}$ is a contraction, we also have
\[
    2^{-(M-n)}
      \sum_{s\in\Sc_{n,M}}\norm{V^sx}^2
      \le\norm{x}^2
      \qquad(x\in\Kc_M).
\]
In particular, the average squared size of the descendants of $x$ does not exceed $\norm{x}^2$.

Suppose now that $v,w\in\Kc_M$ are close to fixed unit vectors $a,b\in\Kc_{n-1}\subseteq\Kc_M$. Although the map $W_m$ is contractive, the individual retractions $V_m^\pm$ need not be; in the cyclic-nilpotent construction of the previous section they have norm $\sqrt2$. Thus a particular branch may enlarge the errors $v-a$ and $w-b$, so the branch pair $(V^sv,V^sw)$ may be far from $(a,b)$. The preceding square-sum estimate shows, however, that this can happen for only a small proportion of the branches.

On each branch for which both descendant vectors remain within distance $\frac12$ of $a$ and $b$, we choose $A_s\in\ball{E_n}$ so that $\Re\ip{A_sV^sv}{V^sw}\ge\mu$. On the other branches we take $A_s=0$. Hence the average of these real parts is positive. We then replace the corresponding boundary block operators by contractions in the next-stage spaces one stage at a time. For the vectors of norm at most $1$ considered in the lemma below, replacing a boundary block operator at stage $m$ by an operator within $\gamma_m$ changes the corresponding inner product by at most $\gamma_m$. Since compression by $W_m$ is contractive, errors made at earlier stages are not enlarged. The accumulated decrease is therefore at most
\[
    \sum_{m=n+1}^M\gamma_m.
\]

The next lemma records this argument quantitatively. In the proof of Theorem~\ref{thm:transitive}, we apply it with $E_m=\Ec(T_m)=T_m^2\C[T_m]$.

\begin{lemma}\label{lem:propagation}
For each $m\in\{n,\ldots,M\}$, let $E_m$ be a linear subspace of $\Bc(\Kc_m)$, and use the contractions $\ball{E_m}$ as the allowed operators at stage $m$. No algebraic relation between the spaces $E_m$ is assumed. Let $\Uc_n$ be the set of vectors in $\Kc_n$ at distance at most $\frac12$ from the unit sphere $S_{\Kc_{n-1}}$ of $\Kc_{n-1}$, that is,
\[
    \Uc_n:=\bigl\{x\in\Kc_n:\operatorname{dist}(x,S_{\Kc_{n-1}})\le\tfrac12\bigr\}.
\]
Suppose that $\mu>0$ and $\gamma_{n+1},\ldots,\gamma_M\ge0$ are such that the following hold:
\begin{enumerate}
    \item[\textup{(a)}] \textup{(finite-stage separation of pairs)}
    \[
        \rho_{E_n}(x,y)\ge\mu
        \qquad\text{for all }x,y\in\Uc_n.
    \]
    \item[\textup{(b)}] \textup{(approximation of boundary block operators)} for every $m\in\{n+1,\ldots,M\}$ and every $A_-,A_+\in\ball{E_{m-1}}$, there is $G\in\ball{E_m}$ such that
    \[
        \bigl\lVert G-W_m^*(A_-\oplus A_+)W_m\bigr\rVert\le\gamma_m.
    \]
\end{enumerate}
If $a,b\in\Kc_{n-1}$ are unit vectors, and $v,w\in\Kc_M$ are vectors of norm at most $1$ with
\[
    \norm{v-a}^2+\norm{w-b}^2\le\frac1{16},
\]
then there is $G\in\ball{E_M}$ such that
\[
    \Re\ip{Gv}{w}
      \ge
      \frac34\,\mu
      -\sum_{m=n+1}^M\gamma_m .
\]
\end{lemma}

\begin{proof}
Call a branch $s\in\Sc_{n,M}$ \emph{good} if
\[
    \norm{V^sv-a}\le\tfrac12,
    \qquad
    \norm{V^sw-b}\le\tfrac12,
\]
and \emph{bad} otherwise, and let $\beta$ be the number of bad branches. If $s$ is bad, then $\norm{V^sv-a}^2+\norm{V^sw-b}^2>\frac14$. Moreover, $a$ and $b$ are fixed by every $V^s$, so that $V^sv-a=V^s(v-a)$ and $V^sw-b=V^s(w-b)$. Using the contractivity of $W_{n,M}$, we therefore get
\[
    \tfrac14\beta
      \le\sum_{s\in\Sc_{n,M}}
      \bigl(\norm{V^s(v-a)}^2+\norm{V^s(w-b)}^2\bigr)
      \le2^{M-n}\bigl(\norm{v-a}^2+\norm{w-b}^2\bigr)
      \le\tfrac1{16}\,2^{M-n}.
\]
Thus $\beta\le\frac14\,2^{M-n}$, that is, at least three quarters of the $2^{M-n}$ branches are good.

We now choose an operator $A_s\in\ball{E_n}$ for each branch $s$. Let $s$ be a good branch, so that the vectors $V^sv$ and $V^sw$ lie in $\Uc_n$. Using hypothesis \textup{(a)} for these vectors, and multiplying the resulting contraction by a suitable unimodular scalar, we obtain $A_s\in\ball{E_n}$ such that
\[
    \Re\ip{A_sV^sv}{V^sw}\ge\mu.
\]
For every bad branch $s$, we set $A_s:=0$. Using \eqref{eq:block-average}, we get
\[
    \Re\Bigl\langle
       W_{n,M}^*
       \left(\bigoplus_{s\in\Sc_{n,M}}A_s\right)
       W_{n,M}v,w
    \Bigr\rangle
    =2^{-(M-n)}\sum_{s\in\Sc_{n,M}}\Re\ip{A_sV^sv}{V^sw}
    \ge
    \tfrac34\,\mu.
\]

It remains to merge the operators $A_s$ into a single contraction, that is, to find $G\in\ball{E_M}$ such that
\begin{equation}\label{eq:merging}
    \left\|G-W_{n,M}^*
      \left(\bigoplus_{s\in\Sc_{n,M}}A_s\right)
      W_{n,M}\right\|
       \le\sum_{m=n+1}^M\gamma_m .
\end{equation}
Indeed, since $\norm v,\norm w\le1$, replacing
\[
    W_{n,M}^*
      \left(\bigoplus_{s\in\Sc_{n,M}}A_s\right)
      W_{n,M}
\]
by such a $G$ changes the inner product with $v,w$ by at most $\sum_{m=n+1}^M\gamma_m$, which gives the desired estimate. We show that such a $G$ exists for every family $(A_s)_{s\in\Sc_{n,M}}$ with $A_s\in\ball{E_n}$ for every $s$. We proceed by induction on $M-n$, where we allow $M=n$ as the base case. In that case, the family consists of a single operator $A$ and $W_{n,n}=I_{\Kc_n}$, so that we may take $G:=A$. Let $M>n$, and assume that the assertion holds with $M-1$ in place of $M$. For each sign $\sigma\in\{-,+\}$, using the induction hypothesis for the family $(A_{(s',\sigma)})_{s'\in\Sc_{n,M-1}}$, we obtain $G_\sigma\in\ball{E_{M-1}}$ such that $\norm{G_\sigma-X_\sigma}\le\sum_{m=n+1}^{M-1}\gamma_m$, where
\[
    X_\sigma:=W_{n,M-1}^*
      \left(\bigoplus_{s'\in\Sc_{n,M-1}}A_{(s',\sigma)}\right)
      W_{n,M-1}.
\]
From \eqref{eq:column-factor}, we have
\[
    W_{n,M}^*
      \left(\bigoplus_{s\in\Sc_{n,M}}A_s\right)
      W_{n,M}
    =W_M^*(X_-\oplus X_+)W_M .
\]
The operator $(G_-\oplus G_+)-(X_-\oplus X_+)$ has norm $\max_\sigma\norm{G_\sigma-X_\sigma}$, and compressing it by the contraction $W_M$ does not increase its norm. Thus
\[
    \bigl\lVert W_M^*(X_-\oplus X_+)W_M-W_M^*(G_-\oplus G_+)W_M\bigr\rVert
      \le\max_{\sigma}\norm{G_\sigma-X_\sigma}
      \le\sum_{m=n+1}^{M-1}\gamma_m .
\]
It remains to apply hypothesis \textup{(b)} with $m=M$ to $G_-$ and $G_+$. This gives $G\in\ball{E_M}$ with $\norm{G-W_M^*(G_-\oplus G_+)W_M}\le\gamma_M$, and \eqref{eq:merging} follows from the triangle inequality.
\end{proof}

\begin{remark}\label{rem:constants}
The constants $\frac12$, $\frac1{16}$ and $\frac34$, and the geometric sequence used below, have no significance beyond keeping the bookkeeping concrete. The particular numerical choices above serve only to ensure three qualitative features: a fixed neighborhood on which pairs of vectors have a positive separation margin, a fixed positive proportion of good branches, and summable approximation errors which are small compared with the earlier separation margins. The same proof works with many other numerical choices.
\end{remark}

\section{The inductive construction and its limit}\label{sec:iteration}

\subsection{Choice of the perturbation bounds}\label{subsec:scales}

Let
\[
    \theta_m:=2^{-m-2}\quad(m\ge1),\qquad\text{so that}\qquad\sum_{m=j+1}^{\infty}\theta_m=2^{-j-2}\le\tfrac14\quad(j\ge0).
\]

\begin{center}
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.10\textwidth}>{\raggedright\arraybackslash}p{0.44\textwidth}>{\raggedright\arraybackslash}p{0.38\textwidth}@{}}
\toprule
symbol & meaning & how it is determined\\
\midrule
$\mu_n$ & separation margin at stage $n\ge1$ & provided by Theorem~\ref{thm:inductive-extension}-(ii) when $T_n$ is constructed\\[5pt]
$C_n$ & the constant $C(T_n)\ge\Lambda(T_n)$ of Theorem~\ref{thm:inductive-extension}-(iii); it controls the boundary approximation in the next step and the perturbation estimates for the polynomials $q_A$ representing contractions $A\in\Ec(T_n)$ & determined by $T_n$\\[5pt]
$\tau_{n+1}$ & compatibility bound for $\norm{T_{n+1}-T_n\otimes I_{D_{n+1}}}$ & chosen after $\mu_j$ and $C_j$ are known for all $j\le n$\\[5pt]
$\gamma_{n+1}$ & bound for the boundary approximation in the step from stage $n$ to stage $n+1$ & defined by $\gamma_{n+1}:=C_n\tau_{n+1}$\\
\bottomrule
\end{tabular}
\end{center}

We start with $\Kc_0:=\C$ and $T_0:=0$. Suppose that $T_0,\ldots,T_n$ and $\mu_1,\ldots,\mu_n$ have been constructed. Since the corresponding constants $C_0,\ldots,C_n$ are now known, we may choose $\tau_{n+1}>0$ so that the perturbation $T_{n+1}-T_n\otimes I_{D_{n+1}}$ and the boundary-approximation error are small compared with each earlier separation margin. More precisely, we require
\begin{equation}\label{eq:scale-choice}
    \Bigl(\max_{0\le j\le n}C_j\Bigr)\tau_{n+1}
    \le
    \theta_{n+1}\min\{1,\mu_1,\ldots,\mu_n\}.
\end{equation}
When $n=0$, the minimum is to be read as $1$. Condition \eqref{eq:scale-choice} serves two purposes. It makes the accumulated boundary approximations small compared with every earlier separation margin. It also ensures that, if $A\in\ball{\Ec(T_j)}$, then at every later stage $m$, the operator $q_A(T_m)$ is close to the ampliation of $A$ to $\Kc_m$.

The order of choices matters here. Every constant used to choose $\tau_{n+1}$ must already be fixed and therefore cannot depend on $\tau_{n+1}$. The only subtlety is that the dimension $D_{n+1}$ may itself depend on $\tau_{n+1}$, so a continuity argument on a fixed operator space is not available. This is why Lemma~\ref{lem:lipschitz} is stated for contractions on an arbitrary Hilbert space and why the constant $C(N)$ in Theorem~\ref{thm:inductive-extension} does not depend on $\tau$ or $D$.

\begin{proposition}\label{prop:iteration}
There exist finite-dimensional Hilbert spaces $\Kc_n$ and cyclic nilpotent operators $T_n\in\Bc(\Kc_n)$ $(n\ge0)$, and integers $D_n$ and numbers $\tau_n,\mu_n>0$ $(n\ge1)$. Writing $d_n:=\dim\Kc_n$, they satisfy
\[
    \Kc_0=\C,\qquad T_0=0,\qquad \Kc_n=\Kc_{n-1}\otimes\C^{D_n},\qquad D_n\ge2d_{n-1}+1,
\]
and the following assertions hold. Let $\iota_n,V_n^\pm,W_n$ be the maps defined in \eqref{eq:boundary-maps} for $\Kc_n=\Kc_{n-1}\otimes\C^{D_n}$, and set
\[
    C_n:=C(T_n),\qquad
    \gamma_n:=C_{n-1}\tau_n.
\]
For $n\ge1$, let
\[
    \Uc_n:=\bigl\{v\in\Kc_n:\operatorname{dist}\bigl(v,\iota_n(S_{\Kc_{n-1}})\bigr)\le\tfrac12\bigr\}.
\]
\begin{enumerate}
    \item[\textup{(i)}] $\norm{T_n-T_{n-1}\otimes I_{D_n}}\le\tau_n$ and $\norm{T_n}\le\sum_{j=1}^{n}\tau_j\le\frac14$ for $n\ge1$.
    \item[\textup{(ii)}] for $n\ge1$,
    \[
        \rho_{\Ec(T_n)}(v,w)\ge\mu_n
        \qquad\text{for all }v,w\in\Uc_n.
    \]
    \item[\textup{(iii)}] for $n\ge1$ and all $A_-,A_+\in\ball{\Ec(T_{n-1})}$, there is $G\in\ball{\Ec(T_n)}$ with
    \[
        \norm{G-W_n^*(A_-\oplus A_+)W_n}\le\gamma_n.
    \]
\end{enumerate}
Moreover, the parameters may be chosen so that, for all $m>j\ge0$,
\begin{equation}\label{eq:scale-bounds}
    C_j\tau_m\le\theta_m,\qquad
    \gamma_m\le\theta_m\,\mu_j\quad\text{if }j\ge1.
\end{equation}
Consequently,
\begin{equation}\label{eq:scale-sums}
    \sum_{m=j+1}^{\infty}C_j\tau_m\le2^{-j-2}\quad(j\ge0),
    \qquad
    \sum_{m=j+1}^{\infty}\gamma_m\le\tfrac14\mu_j\quad(j\ge1).
\end{equation}
At each step of the construction, $\tau_{n+1}$ may in addition be required to satisfy $\tau_{n+1}\le\delta_n$, where $\delta_n>0$ is any number determined by $T_0,\ldots,T_n$ and $\mu_1,\ldots,\mu_n$.
\end{proposition}

\begin{proof}
We proceed by induction on $n$. Suppose that $T_0,\ldots,T_n$ and $\mu_1,\ldots,\mu_n$ have been constructed. We choose $\tau_{n+1}>0$ satisfying \eqref{eq:scale-choice} and $\tau_{n+1}\le\delta_n$. Since $C_0\ge1$, from \eqref{eq:scale-choice} we have $\tau_{n+1}\le\theta_{n+1}\le\frac14$. Moreover, $\norm{T_n}\le\frac14$, which follows from (i) for $n\ge1$, and from $T_0=0$ for $n=0$. Thus $N:=T_n$ and $\tau:=\tau_{n+1}$ satisfy the hypotheses of Theorem~\ref{thm:inductive-extension}. The theorem provides an integer $D_{n+1}\ge2d_n+1$, a cyclic nilpotent operator $T_{n+1}$ on $\Kc_{n+1}:=\Kc_n\otimes\C^{D_{n+1}}$, and a number $\mu_{n+1}>0$ for which the finite-stage separation estimate for pairs of vectors holds. Part (i) of the theorem gives $\norm{T_{n+1}-T_n\otimes I_{D_{n+1}}}\le\tau_{n+1}$, and consequently
\[
    \norm{T_{n+1}}\le\norm{T_n}+\tau_{n+1}\le\sum_{j=1}^{n+1}\tau_j\le\sum_{j=1}^{\infty}\theta_j=\tfrac14 .
\]
Parts (ii) and (iii) of the theorem give (ii) and (iii) for $n+1$, with the boundary-approximation bound $C_n\tau_{n+1}=\gamma_{n+1}$.

It remains to verify the scale bounds. Let $m>j\ge0$. Using the condition \eqref{eq:scale-choice} with $m-1\ge j$ in place of $n$, we get $C_j\tau_m\le\theta_m$ and, if $j\ge1$,
\[
    \gamma_m=C_{m-1}\tau_m\le\theta_m\min\{1,\mu_1,\ldots,\mu_{m-1}\}\le\theta_m\,\mu_j .
\]
Summing over $m>j$, we obtain the remaining assertions.
\end{proof}

\subsection{The limiting operator}
\label{subsec:limit}

The maps $\iota_{n+1}$ from Proposition~\ref{prop:iteration} are isometries. Writing $f_1,\ldots,f_{D_{n+1}}$ for the standard basis of $\C^{D_{n+1}}$, we have $\iota_{n+1}(a)=a\otimes\Omega_{n+1}$ with the unit vector $\Omega_{n+1}:=\tfrac1{\sqrt2}(f_1+f_{D_{n+1}})$. They define the Hilbert-space inductive limit
\[
    \Kc_0\xrightarrow{\ \iota_1\ }\Kc_1\xrightarrow{\ \iota_2\ }\Kc_2\xrightarrow{\ \iota_3\ }\cdots,\qquad\Hil:=\varinjlim\,(\Kc_n,\iota_{n+1}).
\]
More explicitly, we identify each $\Kc_{n-1}$ with the subspace $\iota_n(\Kc_{n-1})$ of $\Kc_n$, so that $\Kc_0\subseteq \Kc_1\subseteq\cdots$, and we define $\Hil$ to be the completion of $\bigcup_n\Kc_n$. Then $\Hil$ is a separable Hilbert space, and it is infinite-dimensional since $\dim \Kc_n\ge2^n$. Let $P_n\in\Bc(\Hil)$ denote the orthogonal projection onto $\Kc_n$. Under this identification, the maps $V_n^\pm$ of \eqref{eq:boundary-maps} are retractions of $\Kc_n$ onto $\Kc_{n-1}$, and the associated map $W_n$ is a contraction. Thus the hypotheses of \S~\ref{sec:propagation} are satisfied.

An operator $X\in\Bc(\Kc_n)$ has a canonical ampliation $X\otimes I_{D_{n+1}}\in\Bc(\Kc_{n+1})$. The mapping $X\mapsto X\otimes I_{D_{n+1}}$ is an isometric unital $*$-homomorphism. Moreover, it is compatible with the connecting maps, that is, the square
\[
\begin{tikzcd}
\Kc_n \arrow[r,"\iota_{n+1}"] \arrow[d,"X"'] & \Kc_{n+1} \arrow[d,"X\otimes I_{D_{n+1}}"]\\
\Kc_n \arrow[r,"\iota_{n+1}"'] & \Kc_{n+1}
\end{tikzcd}
\]
commutes, since $(X\otimes I_{D_{n+1}})(a\otimes\Omega_{n+1})=Xa\otimes\Omega_{n+1}$. This compatibility gives the following canonical extension.

\begin{lemma}\label{lem:extension}
For each $n\ge0$, there is an isometric unital $*$-homomorphism
\[
    \operatorname{Ext}_n:\Bc(\Kc_n)\longrightarrow\Bc(\Hil)
\]
with the following property. If $X\in\Bc(\Kc_n)$ and $m\ge n$, then $\operatorname{Ext}_n(X)$ maps $\Kc_m$ into itself and its restriction to $\Kc_m$ is
\[
    X\otimes I_{D_{n+1}}\otimes\cdots\otimes I_{D_m}
    \in\Bc(\Kc_n\otimes\C^{D_{n+1}}\otimes\cdots\otimes\C^{D_m}).
\]
We write
\[
    \widehat X:=\operatorname{Ext}_n(X)
\]
for this canonical extension. In particular,
\[
    \norm{\widehat X}=\norm X,\qquad
    \widehat{q(X)}=q(\widehat X)
    \quad\text{for every polynomial }q.
\]
Moreover, $\widehat X$ commutes with $P_m$ for every $m\ge n$, and the extension maps are compatible with ampliation:
\[
    \operatorname{Ext}_{n+1}(X\otimes I_{D_{n+1}})=\operatorname{Ext}_n(X),
\]
equivalently, $\widehat{X\otimes I_{D_{n+1}}}=\widehat X$.
\end{lemma}

\begin{proof}
For $m\ge n$, let $X^{(m)}:=X\otimes I_{D_{n+1}}\otimes\cdots\otimes I_{D_m}\in\Bc(\Kc_m)$. Since ampliation is compatible with the embeddings $\iota_m$, the operator $X^{(m+1)}$ restricts to $X^{(m)}$ on $\Kc_m$. Thus the operators $X^{(m)}$ fit together to give a linear operator on $\bigcup_m\Kc_m$, and since each $X^{(m)}$ has norm $\norm X$, this operator has norm $\norm X$. As $\bigcup_m\Kc_m$ is dense in $\Hil$, it extends to an operator $\widehat X\in\Bc(\Hil)$ with $\norm{\widehat X}=\norm X$. The uniqueness is clear, since $\widehat X$ is prescribed on a dense subspace.

For each $m\ge n$, the mapping $X\mapsto X^{(m)}$ is a unital $*$-homomorphism. Thus, for $X,X'\in\Bc(\Kc_n)$, the identities $\widehat{XX'}=\widehat X\,\widehat{X'}$, $\widehat{X+X'}=\widehat X+\widehat{X'}$ and $\widehat{I_{\Kc_n}}=I_{\Hil}$ hold on each $\Kc_m$, and hence on $\Hil$ by density. Similarly, $\widehat{X^*}$ is the adjoint of $\widehat X$, since $\ip{\widehat Xu}{u'}=\ip{u}{\widehat{X^*}u'}$ for all $u,u'\in\bigcup_m\Kc_m$. It follows that both $\widehat X$ and its adjoint leave $\Kc_m$ invariant for $m\ge n$, which is equivalent to saying that $\widehat X$ commutes with $P_m$. Finally, $\widehat{X\otimes I_{D_{n+1}}}=\widehat X$, because the two operators agree on $\Kc_m$ for every $m\ge n+1$.
\end{proof}

The limiting operator is obtained from the canonical extensions $\widehat T_n$. Since the compatibility bounds are summable, these extensions form a Cauchy sequence in $\Bc(\Hil)$, and $T$ is defined to be its limit. If $A\in\ball{\Ec(T_M)}$, the next proposition shows that $q_A(T)$ is close to the canonical extension $\widehat A$. This follows because $C_M\ge\Lambda(T_M)$ was fixed before the later compatibility bounds $\tau_m$, $m>M$, were chosen.

\begin{proposition}\label{prop:limit}
Let $T_n$, $\tau_n$ and $\theta_n$ be as in Proposition~\ref{prop:iteration}, and use the notation $\widehat X=\operatorname{Ext}_n(X)$ of Lemma~\ref{lem:extension}.
\begin{enumerate}
    \item[\textup{(i)}] The canonical extensions satisfy $\norm{\widehat T_{n+1}-\widehat T_n}\le\tau_{n+1}$, and hence converge in the operator norm to an operator
    \[
        T:=\lim_{n\to\infty}\widehat T_n\in\Bc(\Hil),
    \]
    which satisfies
    \begin{equation}\label{eq:tail}
        \norm{T-\widehat T_M}\le\sum_{m=M+1}^\infty\tau_m\quad(M\ge0),\qquad\norm T\le\tfrac14 .
    \end{equation}
    \item[\textup{(ii)}] Let $M\ge0$ and $A\in\ball{\Ec(T_M)}$, and let $q_A$ be the polynomial of Definition~\ref{def:separators}. Then $\widehat A$ is a contraction which commutes with $P_M$ and restricts to $A$ on $\Kc_M$, and evaluating the representing polynomial $q_A$ at $T$ gives an operator close to $\widehat A$:
    \begin{equation}\label{eq:realization}
        \bigl\lVert q_A(T)-\widehat A\bigr\rVert\le\sum_{m=M+1}^{\infty}\theta_m=2^{-M-2} .
    \end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
(i) Since $\widehat{T_n\otimes I_{D_{n+1}}}=\widehat T_n$ by Lemma~\ref{lem:extension}, the operator $\widehat T_{n+1}-\widehat T_n$ is the canonical extension of $T_{n+1}-T_n\otimes I_{D_{n+1}}$. From Proposition~\ref{prop:iteration}-(i), its norm is at most $\tau_{n+1}$. Since $\sum_{m=1}^{\infty}\tau_m\le\sum_{m=1}^{\infty}\theta_m<\infty$, the sequence $(\widehat T_n)$ is Cauchy in $\Bc(\Hil)$, and hence converges in norm to an operator $T$. Summing the increments, we get \eqref{eq:tail}, where the bound $\norm T\le\frac14$ follows from the case $M=0$, as $\widehat T_0=0$.

(ii) Let $A\in\ball{\Ec(T_M)}$. By Lemma~\ref{lem:extension}, $\widehat A=q_A(\widehat T_M)$ has norm $\norm A\le1$, commutes with $P_M$, and restricts to $A$ on $\Kc_M$. Since $T$ and $\widehat T_M$ are contractions, using Lemma~\ref{lem:lipschitz} together with $\Lambda(T_M)\le C_M$, \eqref{eq:tail} and \eqref{eq:scale-sums}, we get
\[
    \norm{q_A(T)-q_A(\widehat T_M)}\le C_M\norm{T-\widehat T_M}\le\sum_{m=M+1}^{\infty}C_M\tau_m\le\sum_{m=M+1}^{\infty}\theta_m .\qedhere
\]
\end{proof}

Although each $T_n$ acts on a finite-dimensional space, its canonical extension to $\Hil$ need not be compact. In fact, $\widehat T_n$ is not compact for any $n\ge1$. This point is worth recording: if the approximants $\widehat T_n$ were compact, then their norm limit $T$ would also be compact, whereas compact operators on an infinite-dimensional Hilbert space have non-trivial invariant subspaces \cite{AS}.

\begin{remark}\label{rem:noncompact}
Let $n\ge1$. Since $\widehat T_n^{\,d_n}=0$, the operator $\widehat T_n$ is nilpotent. We show that it is not compact. As $T_n\ne0$, we may pick a unit vector $x\in\Kc_n$ with $T_nx\ne0$. For each $m>n$, let $\omega_m\in\C^{D_m}$ be a unit vector orthogonal to $\Omega_m$, and put
\[
    e_m:=x\otimes\Omega_{n+1}\otimes\cdots\otimes\Omega_{m-1}\otimes\omega_m\in\Kc_m .
\]
Each $e_m$ is a unit vector in $\Kc_m$ which is orthogonal to $\Kc_{m-1}$, so that the vectors $e_m$ $(m>n)$ are orthonormal. On the other hand, $\norm{\widehat T_ne_m}=\norm{T_nx}>0$ for every $m$. As a compact operator maps an orthonormal sequence to a sequence tending to $0$ in norm, $\widehat T_n$ is not compact. Thus this norm approximation by nilpotent operators does not imply that $T$ is compact.
\end{remark}

\subsection{Maps between successive stages: a glossary}\label{subsec:stage-maps}

Before proving transitivity, we summarize the maps used to pass between successive stages. For $n\ge1$, the maps from \eqref{eq:boundary-maps} have domains and codomains
\[
    \iota_n:\Kc_{n-1}\to\Kc_n,\qquad
    V_n^\pm:\Kc_n\to\Kc_{n-1},\qquad
    W_n:\Kc_n\to\Kc_{n-1}\oplus\Kc_{n-1}.
\]
The embedding $\iota_n$ identifies $\Kc_{n-1}$ with a subspace of $\Kc_n$; the retractions $V_n^\pm$ recover the two boundary components; and $W_n$ records them simultaneously. In particular,
\[
    \iota_n^*=\tfrac12(V_n^-+V_n^+),
\]
and $V_n^-$, $V_n^+$ and $\iota_n^*$ are left inverses of $\iota_n$.

Three operator constructions should be kept distinct. The \emph{ampliation}
\[
    X\longmapsto X\otimes I_{D_n}
\]
places the same operator on every copy of $\Kc_{n-1}$ and is the reference construction in the estimate
\[
    \norm{T_n-T_{n-1}\otimes I_{D_n}}\le\tau_n.
\]
The \emph{boundary block map}
\[
    \Phi_n(A_-,A_+):=W_n^*(A_-\oplus A_+)W_n
      =A_-\oplus0\oplus\cdots\oplus0\oplus A_+
\]
places separately prescribed operators on the two boundary copies; Proposition~\ref{prop:iteration}-(iii) approximates such a block operator by a contraction in $\Ec(T_n)$. Finally, the canonical extension
\[
    \operatorname{Ext}_n:\Bc(\Kc_n)\to\Bc(\Hil)
\]
carries a finite-stage operator to the inductive-limit Hilbert space and is compatible with ampliation.

The exact maps themselves introduce no approximation. Approximation enters in three places: replacing $T_{n-1}\otimes I_{D_n}$ by $T_n$, replacing a prescribed boundary block operator by a contraction in $\Ec(T_n)$, and, in the passage to the limit, replacing the canonical extension $\widehat A$ of a contraction $A=q_A(T_M)$ by $q_A(T)$. These errors are bounded respectively by $\tau_n$, by $\gamma_n=C_{n-1}\tau_n$, and by the estimate in Proposition~\ref{prop:limit}-(ii).

\subsection{Transitivity and quasinilpotence}\label{subsec:transitivity}

The proof combines two facts. The propagation lemma carries a fixed positive separation bound to every later finite stage. Proposition~\ref{prop:limit} then replaces the resulting finite-stage separating contraction by a polynomial in $T$, with an error tending to zero.

\begin{theorem}[Transitivity of the limit]\label{thm:transitive}
The operator $T\in\Bc(\Hil)$ of Proposition~\ref{prop:limit} is transitive.
\end{theorem}

\begin{proof}
In view of Proposition~\ref{prop:transitivity}, we must show that any two unit vectors $\xi,\zeta\in\Hil$ are separated by a polynomial in $T$. As in \S~\ref{subsec:limit}, each $\Kc_n$ is regarded as a subspace of $\Hil$. As $\bigcup_n\Kc_n$ is dense in $\Hil$, we can find $n\ge1$ and unit vectors $a,b\in\Kc_{n-1}$ with
\[
    \norm{\xi-a}^2+\norm{\zeta-b}^2<\frac1{16}.
\]
We keep $n$ fixed, and let $\mu_n>0$ be the separation margin of Proposition~\ref{prop:iteration}-(ii). For $M>n$, let
\[
    P_M:\Hil\longrightarrow\Kc_M
\]
be the orthogonal projection, and put
\[
    v_M:=P_M\xi,\qquad w_M:=P_M\zeta.
\]
The vectors $v_M$ and $w_M$ have norm at most $1$. Since $a$ and $b$ lie in $\Kc_M$, they are fixed by $P_M$, and so $\norm{v_M-a}\le\norm{\xi-a}$ and $\norm{w_M-b}\le\norm{\zeta-b}$. In particular, $\norm{v_M-a}^2+\norm{w_M-b}^2<\frac1{16}$.

Fix $M>n$. We apply Lemma~\ref{lem:propagation} to the chain $\Kc_{n-1}\subseteq\cdots\subseteq \Kc_M$, with the retractions $V_m^\pm$, the spaces $E_m:=\Ec(T_m)$, and the vectors $v_M,w_M$. Hypothesis \textup{(a)} of the lemma is Proposition~\ref{prop:iteration}-(ii) with $\mu=\mu_n$, and hypothesis \textup{(b)} is Proposition~\ref{prop:iteration}-(iii) with $\gamma_m=C_{m-1}\tau_m$. Since $\sum_{m=n+1}^{\infty}\gamma_m\le\frac14\mu_n$ by \eqref{eq:scale-sums}, the lemma gives us $G_M\in\ball{\Ec(T_M)}$ such that
\[
    \Re\ip{G_Mv_M}{w_M}\ge\tfrac34\mu_n-\tfrac14\mu_n=\tfrac12\mu_n .
\]
This lower bound does not depend on $M$. It remains to transfer this lower bound from $(v_M,w_M)$ to $(\xi,\zeta)$, and from $G_M$ to a polynomial in $T$.

Let $q_M:=q_{G_M}$ be the unique representing polynomial from Definition~\ref{def:separators}, so that $G_M=q_M(T_M)$. From Proposition~\ref{prop:limit}-(ii), the canonical extension $\widehat G_M$ is a contraction which commutes with $P_M$ and restricts to $G_M$ on $\Kc_M$. Since $\widehat G_M$ commutes with $P_M$, the cross terms vanish. As $v_M=P_M\xi$ and $w_M=P_M\zeta$, we therefore have
\[
    \ip{\widehat G_M\xi}{\zeta}=\ip{G_Mv_M}{w_M}+\ip{\widehat G_M(I_{\Hil}-P_M)\xi}{(I_{\Hil}-P_M)\zeta}.
\]
Moreover, $\norm{q_M(T)-\widehat G_M}\le\sum_{m=M+1}^{\infty}\theta_m$ by \eqref{eq:realization}. Combining these, we have
\[
    \Re\ip{q_M(T)\xi}{\zeta}\ge\tfrac12\mu_n-\norm{(I_{\Hil}-P_M)\xi}\,\norm{(I_{\Hil}-P_M)\zeta}-\sum_{m=M+1}^{\infty}\theta_m .
\]
Since $P_M\to I_{\Hil}$ strongly and $\sum_{m=M+1}^{\infty}\theta_m\to0$, the last two terms tend to $0$. Thus $\Re\ip{q_M(T)\xi}{\zeta}\ge\frac14\mu_n>0$ for all sufficiently large $M$, which shows that the pair $(\xi,\zeta)$ is separated by a polynomial in $T$.
\end{proof}

It remains to discuss quasinilpotence. Being a norm limit of the nilpotent operators $\widehat T_n$ does not by itself make $T$ quasinilpotent, since the spectral radius is not continuous in the operator norm. We therefore impose one more condition on the compatibility bounds, as permitted by the final clause of Proposition~\ref{prop:iteration}. Since $\widehat T_n^{\,d_n}=0$, Lemma~\ref{lem:perturbation} bounds $\norm{T^{d_n}}$ by $d_n\norm{T-\widehat T_n}$, and it suffices to make the tails $\sum_{m>n}\tau_m$ so small that $\norm{T^{d_n}}^{1/d_n}\to0$. The condition \eqref{eq:qn-condition} below achieves this.

\begin{corollary}[Quasinilpotence]\label{cor:qn}
The compatibility bounds $\tau_n$ in Proposition~\ref{prop:iteration} may be chosen so as to satisfy, in addition to the requirements stated there, the condition
\begin{equation}\label{eq:qn-condition}
    d_n\sum_{m=n+1}^{\infty}\tau_m\le(n+1)^{-d_n}\qquad(n\ge0).
\end{equation}
For any such choice, the operator $T$ of Proposition~\ref{prop:limit} is quasinilpotent, and it is transitive by Theorem~\ref{thm:transitive}.
\end{corollary}

\begin{proof}
The quantity
\[
    \delta_n:=\frac{\theta_{n+1}}{d_n\,(n+1)^{d_n}}
\]
is determined by the data available through stage $n$. Thus, by the last assertion of Proposition~\ref{prop:iteration}, we may require that $\tau_{n+1}\le\delta_n$ for every $n\ge0$. Let $n\ge0$ and $m>n$. Since $d_{m-1}\ge d_n$ and $m\ge n+1$, the condition $\tau_m\le\delta_{m-1}$ gives
\[
    d_n\,(n+1)^{d_n}\,\tau_m\le d_{m-1}\,m^{d_{m-1}}\,\tau_m\le\theta_m .
\]
Summing over $m>n$, we get $d_n\sum_{m=n+1}^{\infty}\tau_m\le(n+1)^{-d_n}\sum_{m=n+1}^{\infty}\theta_m\le(n+1)^{-d_n}$, which is \eqref{eq:qn-condition}.

For such a choice, since $T_n^{d_n}=0$, we have $\widehat T_n^{\,d_n}=0$. As $T$ and $\widehat T_n$ are contractions, using Lemma~\ref{lem:perturbation} together with \eqref{eq:tail} and \eqref{eq:qn-condition}, we get
\[
    \norm{T^{d_n}}=\norm{T^{d_n}-\widehat T_n^{\,d_n}}\le d_n\norm{T-\widehat T_n}\le d_n\sum_{m=n+1}^{\infty}\tau_m\le(n+1)^{-d_n}.
\]
Taking $d_n$th roots, we get $\norm{T^{d_n}}^{1/d_n}\le(n+1)^{-1}$, which tends to $0$ as $n\to\infty$. As the spectral radius of $T$ equals $\inf_m\norm{T^m}^{1/m}$, it is $0$, that is, $T$ is quasinilpotent.
\end{proof}

\begin{remark}\label{rem:models}
The binary branching in the propagation argument is not essential. At each stage one may instead use retractions $V^1,\ldots,V^r:\Kc_m\to\Kc_{m-1}$ and weights $p_j>0$ with $\sum_{j=1}^r p_j=1$, provided that
\[
    \Kc_m\longrightarrow\bigoplus_{j=1}^r\Kc_{m-1},\qquad
    u\longmapsto (\sqrt{p_j}\,V^ju)_{j=1}^r
\]
is a contraction. The boundary-approximation hypothesis then concerns $r$ contractions at a time, and the good branches are counted with the corresponding weights.

Thus the transitivity argument requires two logically distinct finite-dimensional inputs: a quantitative separation estimate and the ability to approximate prescribed boundary block operators. In the present construction these are supplied by the cyclic-nilpotent flag and by the interpolation mechanism of \S~\ref{subsec:boundary-approx}, respectively. The quasinilpotence refinement uses, in addition, the nilpotency of the finite-stage operators.
\end{remark}

\section*{Acknowledgements}
In preparing this article, the author used ChatGPT (OpenAI) and Kimi (Moonshot AI) to explore conceptual and expository simplifications of the construction in \cite{Claude26}. The author is responsible for all mathematical claims and arguments in the article.

\appendix
\section{The scalar weights lemma}\label{app:weights}

We prove Lemma~\ref{lem:weights} by cancelling the Taylor coefficients successively. The identity \eqref{eq:roots-of-unity-appendix} below allows us to alter the coefficient of $z^m$ without changing any coefficient of lower degree.

\begin{proof}[Proof of Lemma~\ref{lem:weights}]
For $\lambda\in\C$ and $m\in\mathbb N$, we have
\begin{equation}\label{eq:roots-of-unity-appendix}
    \prod_{\omega^m=1}(1-\omega\lambda z)=1-\lambda^mz^m ,
\end{equation}
where the product is taken over the $m$th roots of unity. Indeed, for $\lambda\ne0$, both sides are polynomials of degree $m$ with constant term $1$ which vanish at the $m$ distinct points $(\omega\lambda)^{-1}$, and the case $\lambda=0$ is trivial.

Let $f(z):=1-z^2$. We inductively construct polynomials $P_0,\ldots,P_{d-1}$, each a finite product of factors $1-\lambda z$ with $\abs\lambda\le\tau$, such that $fP_m\equiv1\pmod{z^{m+1}}$, starting with the empty product $P_0:=1$. Let $1\le m\le d-1$, and suppose that $P_{m-1}$ has been constructed. Since $fP_{m-1}\equiv1\pmod{z^m}$, there is $c\in\C$ such that
\[
    fP_{m-1}\equiv1+c z^m\pmod{z^{m+1}}.
\]
If $c=0$, we let $P_m:=P_{m-1}$. Otherwise, we choose a positive integer $r$ with $\abs c\le r\tau^m$, and $\lambda\in\C$ with $\lambda^m=c/r$, so that $\abs\lambda\le\tau$. Using \eqref{eq:roots-of-unity-appendix}, we get
\[
    Q(z):=\prod_{\omega^m=1}(1-\omega\lambda z)^r
         =\Bigl(1-\frac cr z^m\Bigr)^r
         \equiv1-cz^m\pmod{z^{m+1}}.
\]
Thus $P_m:=P_{m-1}Q$ is again a product of factors of the form $1-\lambda z$ with $\abs\lambda\le\tau$, and we have
\[
    fP_m\equiv(1+cz^m)(1-cz^m)\equiv1\pmod{z^{m+1}}.
\]
The factors of $P_{d-1}$ then have the required property.
\end{proof}

\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}

\end{document}